\documentclass{amsart}

\newif\ifFareyMatrices
\FareyMatricesfalse

\usepackage{amsmath, amssymb}
\usepackage{xcolor}
\usepackage{tikz, tikz-cd}
\usetikzlibrary{arrows.meta,backgrounds,calc,decorations.pathreplacing,decorations.markings,matrix,positioning}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\hypersetup{
	colorlinks = true,
	linkcolor = {blue},
	urlcolor = {red},
	citecolor = {blue}
}
\usepackage[textsize=scriptsize]{todonotes} 

\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\usepackage{pinlabel}

\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newaliascnt{claim}{theorem}

\aliascntresetthe{claim}
\newaliascnt{sublemma}{theorem}

\aliascntresetthe{sublemma}

\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{example}{theorem}
\newtheorem{example}[example]{Example}
\aliascntresetthe{example}

\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\newaliascnt{warning}{theorem}

\aliascntresetthe{warning}
\newaliascnt{question}{theorem}

\aliascntresetthe{question}
\newaliascnt{conjecture}{theorem}

\aliascntresetthe{conjecture}
\newaliascnt{problem}{theorem}

\aliascntresetthe{problem}
\newaliascnt{assumption}{theorem}

\aliascntresetthe{assumption}

\numberwithin{equation}{section}

\newcommand\bR{\mathbb{R}}

\newcommand\bZ{\mathbb{Z}}

\newcommand\cC{\mathcal{C}}

\newcommand\cF{\mathcal{F}}

\newcommand\cP{\mathcal{P}}
\newcommand\cQ{\mathcal{Q}}
\newcommand\cR{\mathcal{R}}

\newcommand\cT{\mathcal{T}}

\DeclareMathOperator{\Stab}{Stab}

\renewcommand{\bold}[1]{\medskip \noindent {\bf #1 }\nopagebreak}

\newcommand{\MCG}{\operatorname{MCG}}
\newcommand{\CAT}{\operatorname{CAT}}
\newcommand{\Lk}{\operatorname{Lk}}
\newcommand{\Min}{\operatorname{Min}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\dev}{\operatorname{dev}}
\newcommand{\hol}{\operatorname{hol}}

\definecolor{navy}{HTML}{173B57}
\definecolor{purple}{HTML}{7A3E9D}
\definecolor{teal}{HTML}{168F8F}
\definecolor{orange}{HTML}{DD6B20}
\definecolor{red}{HTML}{C33A32}
\definecolor{pale}{HTML}{F2F5F7}
\definecolor{graytext}{HTML}{596572}
\definecolor{gammaDark}{RGB}{23,73,179}
\definecolor{spokeBlue}{RGB}{52,152,219}
\definecolor{edgeGray}{RGB}{150,150,150}
\definecolor{pointOrange}{RGB}{250,157,0}
\definecolor{noteRed}{RGB}{237,54,36}
\definecolor{pointGreen}{RGB}{96,186,70}
\definecolor{labelGreen}{RGB}{0,115,59}

\begin{document}

\title{Convex cocompact surface subgroups via CAT($0$) geometry}

\author{Richard Webb}

\author{Alex Wright}


\maketitle

\thispagestyle{empty}


\section{Introduction}

\begin{theorem}\label{T:main}
The mapping class group $\MCG_{0,5}$ of the five times punctured sphere has convex cocompact surface subgroups. \end{theorem}
The construction is explicit and in particular gives the following.
\begin{theorem}\label{T:smallexamples} Let $a,b,c$ be the standard affine Artin generators realized by the three half-twists in \cref{SS:explicitgenerators}, and let $\sigma$ cycle $a\mapsto b\mapsto c\mapsto a$. Set \[\begin{aligned} U&=c^{-3}a^2b^2c^2bc^3,\\ V&=c^{-3}b^{-1}c^{-2}a^4b^{-2}a^3b^{-3}a^{-1}b^{-2}a^{-2}c^{-2}b^3. \end{aligned}\] Let $H\leq \MCG_{0,5}$ be generated by $U,V,\sigma(U),\sigma(V),\sigma^2(U),\sigma^2(V)$. Then $H$ is convex cocompact and is the fundamental group of a closed orientable surface of genus three.
\end{theorem}

Although we do not prove this here, the construction  is also very flexible and gives as many examples in $\MCG_{0,5}$ as could be hoped for. 

Examples in $\MCG_{0,5}$ give rise to examples in all mapping class groups which have a chance of containing convex cocompact surface subgroups.

\begin{corollary}\label{C:All}
Every mapping class group $\MCG_{g,n}$ with $3g-3+n\geq 2$ has convex cocompact surface subgroups.
\end{corollary}

\begin{proof}
Under this assumption, it is well known that there is an isometric embedding of Teichm\"uller spaces $\cT_{0,5} \to \cT_{g,n}$ \cite[Lemma 7.1]{GekhtmanMarkovic}, which is equivariant with respect to an injective homomorphism from a finite index subgroup of $\MCG_{0,5}$ to $\MCG_{g,n}$ \cite[Lemma 10]{AramayonaLeiningerSouto}. Using the first of the equivalent definitions in \cite[Theorem 1.1]{FarbMosher}, we see that the image of a convex cocompact subgroup under this homomorphism is convex cocompact. The result now holds because the intersection of a convex cocompact surface subgroup supplied by \cref{T:main} with a finite index subgroup of $\MCG_{0,5}$ is again a convex cocompact surface subgroup. See also \cite{KentLeiningerShadows, BirmanHilden, RafiSchleimer, AranaHerreraWright} for relevant discussion.
%
%
\end{proof}

\begin{corollary}\label{C:Bundles}
For all $g\geq 2$, there is a 4-manifold $M$ which is a bundle over a closed surface, with fibers closed surfaces of genus $g$, such that $\pi_1(M)$ is Gromov hyperbolic. 
\end{corollary}

\begin{proof}
This follows directly from \cite{Hamenstaedt} and the $n=0$ case of \cref{C:All}. See also \cite{MjSardar}.
\end{proof}

Farb and Mosher \cite{
FarbMosher%
%
} first asked whether convex cocompact closed surface subgroups exist and whether every convex cocompact subgroup is virtually free; and later the first of these questions was seen to be equivalent to a question raised earlier  in \cite{
KapovichLeeb,
%
Kapovich%
%
}. These questions were subsequently discussed in \cite{
Hamenstaedt,
%
HamenstadtProblems,
%
Mosher,
%
MosherSurvey,
%
KentLeiningerShadows,
%
HamenstadtActions,
%
LeiningerSchleimer,
%
KahnWright,
%
RussellSprianoTran,
%
ChaikaHensel,
%
KentLeininger,
%
WrightSpheres,
%
ABDHMW,
%
DDLRS%
%
}.

%
%

For additional characterizations of convex cocompactness, see \cite{
Hamenstaedt,
%
KentLeiningerShadows,
%
KentChristopherUniform,
%
MjSardar,
%
DurhamTaylor,
%
CordesDurham,
%
KimStable,
%
BestvinaBrombergKentLeininger%
%
}. Constructions of convex cocompact subgroups of mapping class groups include \cite{
FarbMosher,
%
KentLeiningerSchleimer,
%
Fujiwara,
%
MangahasTaylor,
%
TaylorTiozzo,
%
KoberdaMangahasTaylor,
%
AbbottHull,
%
RussellSprianoTran,
%
HagenSisto,
%
Tshishiku,
%
Udall%
%
}.
%
%

Results proving that finitely generated purely pseudo-Anosov subgroups are convex cocompact in specific settings include \cite{
KentLeiningerSchleimer,
%
DowdallKentLeininger,
%
KoberdaMangahasTaylor,
%
BestvinaBrombergKentLeininger,
%
LeiningerRussell,
%
Tshishiku,
%
Ryang,
%
ChesserLeininger%
%
}.
Finiteness results for purely pseudo-Anosov subgroups include \cite{
Bowditch,
%
DahmaniFujiwara%
%
}. 
Beyond the papers mentioned above, results on various aspects of convex cocompact subgroups of mapping class groups are given in \cite{
FarbMosherGeometry,
%
KimAlg,
%
GekhtmanMa,
%
ChoiKim%
%
}.

For an overview of constructions of closed surface subgroups of mapping class groups, see \cite[Section~1.1.2]{
KentLeininger%
%
}.
For constructions of closed surface subgroups of Artin groups and further references, see 
\cite{
CrispSageevSapir,
%
JankiewiczSchreve%
%
}.
%
%
%
%
%
%
%
%
%
%
%
%
%
For discussion of negatively curved metrics on surface bundles over surfaces and further references, see \cite[Section 1]{
KentLeininger%
%
} and \cite[Problem~2.23]{
K3%
%
}.

The literature on Artin groups is vast; for a sparse selection of results relevant to the topics of this paper and further references, see \cite{
Squier,
%
CharneyDavis,
%
BradyMcCammondLarge,
%
Charney,
%
CharneyCrisp,
%
Crisp,
%
HuangJankiewiczPrzytycki,
%
HuangOsajdaQuasi,
%
CalvezCisneros,
%
MartinPrzytyckiAbelianSubgroups,
%
MartinPrzytycki,
%
Vaskou,
%
VaskouAcylindrical,
%
CumplidoMartinVaskou,
%
HaettelLattices,
%
HaettelHuang,
%
HuangOsajdaVaskou,
%
JonesVaskou,
%
VaskouAutomorphisms,
%
Haettel%
%
}. General surveys on Artin groups include \cite{McCammond, Boyd}.

\bold{Methodology, AI use, and the story of this paper.} The authors started to work on this problem together in early 2023. Since March 2024, we have had an example we believed to be convex cocompact. This example passed numerous computer tests, but we were unable to complete a proof that it was convex cocompact. 

On July 28, 2026, as part of an extended chat, we prompted  ChatGPT 5.6 Sol as follows: ``Try to use the theory of the 333 Artin group to find a convex cocompact subgroup of $\MCG_{0,5}$. Do not use purely mapping class group techniques, but instead investigate different ideas that make meaningful use of theory and structure visible from the 333 Artin group point of view and not visible form the $\MCG_{0,5}$ point of view.'' At this point we had already shared with the chat background information we learned from Jingyin Huang, including relevant CAT(0) geometry, and had already discussed surface groups in this Artin group. 
This prompt immediately led AI to what we believe is a correct construction, in the form of a pdf and a collection of python verification files. What we present here is what this evolved into after much further work and effort, both with and without AI use, to build a version of the proof which was most satisfactory to us; both the example itself and the way it is presented have changed during this evolution. In particular, the background theory is now nicely developed, with conceptual steps separated from combinatorial checks, and even the latter are  readily verifiable by hand with no computer verification required. 

The motivation for prompting AI as above was that the Deligne complex is CAT($0$), and although we did not see how to use that for our March 2024 example it seemed like the approach that simultaneously we had investigated the least with at least a nonzero chance of providing a breakthrough.

On December 15, 2026, as we were finishing this paper, at our prompting  ChatGPT 6.3 Astra claimed a proof that our original example is convex cocompact, via a computer aided proof involving polyhedral cones. We have not checked that proof and do not present it here. Surprisingly, Astra also claims that our earlier example provably lies outside of the scope of the current paper.

This preliminary version of the paper is written by the authors up to \cref{SS:readlink}. We intend to complete a fully human written version to post to the arxiv, however recent interest including the independent (and quite different) AI assisted overlapping work \cite{PengHexagon2026} motivated us to allow AI to finish writing the end of the paper from our notes and post the result to hexagon. 

In addition to the uses mentioned above, AI was used to check the paper, find relevant literature, produce figures, run sanity checks, and produce visualizations. 

In earlier work on this problem, we used \texttt{flipper}~\cite{SoftwareFlipper}, GAP~\cite{SoftwareGAP} (with KBMAG~\cite{SoftwareKBMAG}), Maple, OpenFst~\cite{SoftwareOpenFst}, Pynini~\cite{SoftwarePynini}, Python, and SageMath. \texttt{flipper} was also used to corroborate the main results of this paper. 

\bold{Acknowledgments.} AW is partially supported by a Simons Fellowship in Mathematics and NSF CAREER Award DMS-2142712. Previously to working with RW, AW worked on this problem with Jeremy Kahn and is very grateful for the many insights gained during that collaboration. 

We are especially grateful to Jingyin Huang for a June 2024 email conversation about the 333 Artin group. Although at the time we did not see how to use the Artin group point of view, what we learned in this conversation played an important role in motivating us to prompt AI as indicated above.   

As we thought about this problem over the past years, we benefited from conversations with many experts, including 
Daniel Allcock, 
Mark Bell, 
Mladen Bestvina, 
Jon Chaika, 
Daniel Groves, 
Sebastian Hensel, 
Derek Holt, 
Pat Hooper, 
Grant Koh, 
Chris Leininger, 
Lee Mosher, 
Julien Paupert, 
Devayani Pradhan, 
Piotr Przytycki, 
Sarah Rees, 
Jacob Russell, 
Saul Schleimer, 
Alessandro Sisto, 
and
Bert Wiest. 
\section{The polar arc complex}

In this expository section we explain our preferred point of view on the following object.  We explain more than is required to place our analysis in context, and will discuss shortly the work of Haettel and Huang that motivates us.

\begin{definition}\label{D:PolarArc}
Fix a sphere with a set $$\{N,S,X_1, X_2, \ldots, X_k\}$$ of $2+k$ labeled marked points; we call $N$ and $S$ the north and south pole respectively, and the $X_i$ the equator points. We assume $k\geq 1$.  A polar arc is an arc joining the north and south poles; all our arcs will be simple. 
The polar arc graph $\cP^{(1)}_{2+k}$ is the graph whose vertices are isotopy classes of polar arcs, with edges when the arcs can be isotoped to have disjoint interiors. The polar arc complex $\cP_{2+k}$ is the flag complex of $\cP^{(1)}_{2+k}$. 
\end{definition}

Thus $\cP_{2+k}$ is a $k-1$ dimensional  simplicial complex. Arguments of Hatcher imply that  $\cP_{2+k}$ is contractible; see \cite{Hatcher} and \cite[Proposition A.10]{AramayonaBuxFlechsigPetrosyanWu}. As can be readily checked in a variety of ways, it is also strongly connected, which means that any two of its maximal simplices can be joined by a path of maximal simplices such that each adjacent pair shares a codimension 1 face. 
%
%
%
%
%
%

Let $\MCG_{0,k+2}^{\{N,S\}}$ denote the subgroup of $\MCG_{0,k+2}$ that preserves the set $\{N,S\}$ of poles. This is an index $\binom{k+2}{2}$ subgroup of $\MCG_{0,k+2}$. Although the full mapping class group $\MCG_{0,k+2}$ does not act on $\cP_{2+k}$, the  subgroup $\MCG_{0,k+2}^{\{N,S\}}$ does act.  

\begin{remark}\label{R:HHS}
\cite[Theorem 1.3]{Kopreski} applies here to give that the graph $\cP_{2+k}^{(1)}$ is a hierarchically hyperbolic space  of rank $k-1$, and hence in particular is not Gromov hyperbolic when $k\geq 3$. (See also \cite{MasurSchleimer,Vokes,KopreskiPrescribed} for related work.)
We do not require these facts here. 
\end{remark}

For later use, we also fix the following terminology. 

\begin{definition}
In the context of \cref{D:PolarArc}, an equator-equator arc is an arc joining two different equator points, and a pole-equator arc is an arc joining a pole to an equator point. 
\end{definition}

Every arc with distinct endpoints defines a simple closed curve called the bounding curve, which can be obtained as the boundary of a suitable small neighborhood of the arc. We call a simple closed curve polar, equator-equator, or pole-equator if it is the bounding curve of an arc of the same type. The Dehn  twist about an arc is by definition the Dehn twist about the bounding curve.

\subsection{Links and covers}\label{SS:Covers}

Consider a disk with $\ell\geq 2$ interior marked points and two boundary marked points. The two boundary marked points are denoted by $N$ and $S$. Let $\cQ_\ell$ denote the graph of   arcs from $S$ to $N$ up to isotopy. The arcs may not be isotopic to a boundary arc, and two distinct vertices are joined by an edge when the arcs can be isotoped to have disjoint interiors. For $k\geq 2$, if $v$ is a vertex of $\cP_{2+k}$, then the 1-skeleton of $\Lk(v)$ is a copy of $\cQ_k$.

Likewise consider a sphere with $\ell+1$ marked points, with one distinguished marked point labeled $NS$.  Let $\cR_\ell$ denote the graph of essential arcs from $NS$ to $NS$. 

If  $\ell\geq 3$ the graphs $\cQ_\ell$ and $\cR_\ell$ are connected. If $\ell=2$ then $\cQ_\ell$ is a countable set of vertices with no edges and $\cR_\ell$ is a point. Sometimes we exclude the $\ell=2$ case to avoid discussions of disconnected covers. 

Contracting the boundary gives a map 
$$p\colon \cQ_\ell \to \cR_\ell.$$
The notation ``$\cP_\ell, \cQ_\ell, \cR_\ell$'' may be remembered in alphabetical order, since one starts with $\cP_{2+\ell}$, cuts an arc to get $\cQ_\ell$, and then collapses the boundary circle to get $\cR_\ell$.

We have the following results, where $T$ denotes the boundary half twist in the disc, which exchanges $N$ and $S$. 

\begin{lemma}\label{L:RegCover}
$p$ is a regular cover.
Moreover $\langle T\rangle$ acts simply transitively on the fiber of any vertex of $\cR_\ell$, and is the Deck group of $p$ when $\ell\geq 3$. 
\end{lemma}

Here it is important that we use graphs rather than simplicial complexes, 
%
%
%
%
and the disc rather than a higher genus surface. %
We give a proof which  provides additional information.

\begin{proof}
Fix a complete hyperbolic metric on the sphere with $\ell+1$ punctures. Fix a small embedded horocycle about the $NS$ cusp, and fix a ``cut point'' $C$ on this horocycle which is not on any of the countably many geodesics from the $NS$ cusp to itself. Fix a choice of two other points, $N$ and $S$, on the horocycle, such that the counterclockwise cyclic order is $C,S,N$. 
This provides a section on vertices 
$$o: V(\cR_\ell) \to V(\cQ_\ell),$$
where to compute $o(v)$ one finds the geodesic representative of $v$, cuts out the horoball, and adjusts the endpoints to $N$ and $S$ without letting them cross $C$ or each other.

Suppose two arcs $a,b$ give adjacent vertices in $\cR_\ell$, and consider their geodesic representatives. The intersections with the horocycle, viewed counterclockwise from $C$, form one of the following patterns: 
$aabb, bbaa, baab, abba.$
%
%
In the first  case ($aabb$) let $\epsilon=1$,  in the second case ($bbaa$) let $\epsilon=-1$, and in the remaining cases ($baab, abba$) let $\epsilon=0$. We see that the unique value of $j$ for which $o(a)$ and $T^j o(b)$ are disjoint is $j=\epsilon$. See \cref{F:four-lift-cases}. 

\begin{figure}[htbp]
\centering
\colorlet{acolor}{blue!65!cyan!80!black}
\colorlet{bcolor}{orange!85!red!85!black}
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[
  line cap=round,line join=round,
  boundary/.style={draw=black!70,line width=.7pt,fill=black!3},
  astrand/.style={draw=acolor,line width=1.15pt},
  bstrand/.style={draw=bcolor,line width=1.15pt},
  every node/.style={font=\small}
]
\expandafter\def\csname liftpath250to-30\endcsname{%
  (-0.2394141,-0.6577848)
   .. controls (-0.3317946,-0.6337682) and (-0.4189620,-0.5907803) .. (-0.4944500,-0.5330754)
   .. controls (-0.5699379,-0.4753705) and (-0.6337180,-0.4030389) .. (-0.6819539,-0.3220346)
   .. controls (-0.7301898,-0.2410302) and (-0.7628932,-0.1514342) .. (-0.7789735,-0.0595969)
   .. controls (-0.7950539,0.0322404) and (-0.7945497,0.1262600) .. (-0.7787248,0.2167729)
   .. controls (-0.7628999,0.3072857) and (-0.7318050,0.3942594) .. (-0.6883740,0.4733521)
   .. controls (-0.6449431,0.5524448) and (-0.5892268,0.6236486) .. (-0.5250567,0.6842673)
   .. controls (-0.4608866,0.7448860) and (-0.3883051,0.7949301) .. (-0.3113367,0.8333235)
   .. controls (-0.2343682,0.8717168) and (-0.1530427,0.8984810) .. (-0.0710347,0.9139102)
   .. controls (0.0109732,0.9293394) and (0.0936471,0.9334597) .. (0.1740088,0.9275694)
   .. controls (0.2543706,0.9216791) and (0.3324152,0.9058036) .. (0.4060213,0.8818526)
   .. controls (0.4796275,0.8579017) and (0.5487987,0.8258967) .. (0.6122798,0.7880045)
   .. controls (0.6757609,0.7501123) and (0.7335607,0.7063487) .. (0.7851956,0.6588573)
   .. controls (0.8368305,0.6113659) and (0.8823117,0.5601568) .. (0.9217756,0.5071579)
   .. controls (0.9612394,0.4541589) and (0.9946973,0.3993749) .. (1.0227333,0.3444086)
   .. controls (1.0507693,0.2894423) and (1.0733937,0.2342945) .. (1.0914742,0.1802031)
   .. controls (1.1095547,0.1261117) and (1.1230997,0.0730747) .. (1.1331202,0.0219768)
   .. controls (1.1431407,-0.0291210) and (1.1496430,-0.0782833) .. (1.1536718,-0.1249327)
   .. controls (1.1577006,-0.1715822) and (1.1592603,-0.2157232) .. (1.1593515,-0.2570220)
   .. controls (1.1594427,-0.2983209) and (1.1580681,-0.3367822) .. (1.1561341,-0.3722454)
   .. controls (1.1542000,-0.4077086) and (1.1517079,-0.4401782) .. (1.1494406,-0.4695982)
   .. controls (1.1471733,-0.4990181) and (1.1451316,-0.5253924) .. (1.1439607,-0.5487080)
   .. controls (1.1427898,-0.5720236) and (1.1424900,-0.5922837) .. (1.1435625,-0.6094660)
   .. controls (1.1446350,-0.6266484) and (1.1470800,-0.6407554) .. (1.1512501,-0.6517144)
   .. controls (1.1554202,-0.6626735) and (1.1613160,-0.6704861) .. (1.1691343,-0.6750000)%
}
\expandafter\def\csname liftpath250to210\endcsname{%
  (-0.2394141,-0.6577848)
   .. controls (-0.3027893,-0.6731468) and (-0.3675477,-0.6811506) .. (-0.4310069,-0.6838390)
   .. controls (-0.4944661,-0.6865275) and (-0.5566355,-0.6839460) .. (-0.6160072,-0.6788320)
   .. controls (-0.6753789,-0.6737180) and (-0.7319790,-0.6660994) .. (-0.7851956,-0.6588573)
   .. controls (-0.8384121,-0.6516152) and (-0.8882770,-0.6447630) .. (-0.9346317,-0.6410211)
   .. controls (-0.9809863,-0.6372793) and (-1.0238623,-0.6366536) .. (-1.0630739,-0.6415684)
   .. controls (-1.1022855,-0.6464832) and (-1.1378612,-0.6569444) .. (-1.1691343,-0.6750000)%
}
\expandafter\def\csname liftpath250to250\endcsname{%
  (-0.2394141,-0.6577848)
   .. controls (-0.3135185,-0.8613849) and (-0.3876228,-1.0649850) .. (-0.4617272,-1.2685850)%
}
\expandafter\def\csname liftpath250to290\endcsname{%
  (-0.2394141,-0.6577848)
   .. controls (-0.2007403,-0.7102896) and (-0.1562773,-0.7580467) .. (-0.1093928,-0.8008970)
   .. controls (-0.0625083,-0.8437472) and (-0.0132245,-0.8817314) .. (0.0355441,-0.9159773)
   .. controls (0.0843127,-0.9502231) and (0.1325680,-0.9807688) .. (0.1779894,-1.0094279)
   .. controls (0.2234108,-1.0380871) and (0.2660140,-1.0648905) .. (0.3039290,-1.0918203)
   .. controls (0.3418439,-1.1187501) and (0.3750910,-1.1458310) .. (0.4019696,-1.1748006)
   .. controls (0.4288483,-1.2037703) and (0.4493765,-1.2346517) .. (0.4617272,-1.2685850)%
}
\expandafter\def\csname liftpath290to250\endcsname{%
  (0.2394141,-0.6577848)
   .. controls (0.2007403,-0.7102896) and (0.1562773,-0.7580467) .. (0.1093928,-0.8008970)
   .. controls (0.0625083,-0.8437472) and (0.0132245,-0.8817314) .. (-0.0355441,-0.9159773)
   .. controls (-0.0843127,-0.9502231) and (-0.1325680,-0.9807688) .. (-0.1779894,-1.0094279)
   .. controls (-0.2234108,-1.0380871) and (-0.2660140,-1.0648905) .. (-0.3039290,-1.0918203)
   .. controls (-0.3418439,-1.1187501) and (-0.3750910,-1.1458310) .. (-0.4019696,-1.1748006)
   .. controls (-0.4288483,-1.2037703) and (-0.4493765,-1.2346517) .. (-0.4617272,-1.2685850)%
}
\expandafter\def\csname liftpath290to290\endcsname{%
  (0.2394141,-0.6577848)
   .. controls (0.3135185,-0.8613849) and (0.3876228,-1.0649850) .. (0.4617272,-1.2685850)%
}
\expandafter\def\csname liftpath290to330\endcsname{%
  (0.2394141,-0.6577848)
   .. controls (0.3027893,-0.6731468) and (0.3675477,-0.6811506) .. (0.4310069,-0.6838390)
   .. controls (0.4944661,-0.6865275) and (0.5566355,-0.6839460) .. (0.6160072,-0.6788320)
   .. controls (0.6753789,-0.6737180) and (0.7319790,-0.6660994) .. (0.7851956,-0.6588573)
   .. controls (0.8384121,-0.6516152) and (0.8882770,-0.6447630) .. (0.9346317,-0.6410211)
   .. controls (0.9809863,-0.6372793) and (1.0238623,-0.6366536) .. (1.0630739,-0.6415684)
   .. controls (1.1022855,-0.6464832) and (1.1378612,-0.6569444) .. (1.1691343,-0.6750000)%
}
\expandafter\def\csname liftpath290to570\endcsname{%
  (0.2394141,-0.6577848)
   .. controls (0.3317946,-0.6337682) and (0.4189620,-0.5907803) .. (0.4944500,-0.5330754)
   .. controls (0.5699379,-0.4753705) and (0.6337180,-0.4030389) .. (0.6819539,-0.3220346)
   .. controls (0.7301898,-0.2410302) and (0.7628932,-0.1514342) .. (0.7789735,-0.0595969)
   .. controls (0.7950539,0.0322404) and (0.7945497,0.1262600) .. (0.7787248,0.2167729)
   .. controls (0.7628999,0.3072857) and (0.7318050,0.3942594) .. (0.6883740,0.4733521)
   .. controls (0.6449431,0.5524448) and (0.5892268,0.6236486) .. (0.5250567,0.6842673)
   .. controls (0.4608866,0.7448860) and (0.3883051,0.7949301) .. (0.3113367,0.8333235)
   .. controls (0.2343682,0.8717168) and (0.1530427,0.8984810) .. (0.0710347,0.9139102)
   .. controls (-0.0109732,0.9293394) and (-0.0936471,0.9334597) .. (-0.1740088,0.9275694)
   .. controls (-0.2543706,0.9216791) and (-0.3324152,0.9058036) .. (-0.4060213,0.8818526)
   .. controls (-0.4796275,0.8579017) and (-0.5487987,0.8258967) .. (-0.6122798,0.7880045)
   .. controls (-0.6757609,0.7501123) and (-0.7335607,0.7063487) .. (-0.7851956,0.6588573)
   .. controls (-0.8368305,0.6113659) and (-0.8823117,0.5601568) .. (-0.9217756,0.5071579)
   .. controls (-0.9612394,0.4541589) and (-0.9946973,0.3993749) .. (-1.0227333,0.3444086)
   .. controls (-1.0507693,0.2894423) and (-1.0733937,0.2342945) .. (-1.0914742,0.1802031)
   .. controls (-1.1095547,0.1261117) and (-1.1230997,0.0730747) .. (-1.1331202,0.0219768)
   .. controls (-1.1431407,-0.0291210) and (-1.1496430,-0.0782833) .. (-1.1536718,-0.1249327)
   .. controls (-1.1577006,-0.1715822) and (-1.1592603,-0.2157232) .. (-1.1593515,-0.2570220)
   .. controls (-1.1594427,-0.2983209) and (-1.1580681,-0.3367822) .. (-1.1561341,-0.3722454)
   .. controls (-1.1542000,-0.4077086) and (-1.1517079,-0.4401782) .. (-1.1494406,-0.4695982)
   .. controls (-1.1471733,-0.4990181) and (-1.1451316,-0.5253924) .. (-1.1439607,-0.5487080)
   .. controls (-1.1427898,-0.5720236) and (-1.1424900,-0.5922837) .. (-1.1435625,-0.6094660)
   .. controls (-1.1446350,-0.6266484) and (-1.1470800,-0.6407554) .. (-1.1512501,-0.6517144)
   .. controls (-1.1554202,-0.6626735) and (-1.1613160,-0.6704861) .. (-1.1691343,-0.6750000)%
}
\def\strand#1#2#3#4#5#6{%
  \draw[#1] \csname liftpath#2to#3\endcsname;
  \draw[#1,dash pattern=on 1pt off 2.5pt]
    (#4:1.35) -- (#4:1.65);
  \node[text=#5color] at (#4:1.95) {$#6$};
}
\def\marks{%
  \foreach \name/\ang in {C/180,S/250,N/290}{%
    \fill (\ang:.7) circle[radius=1.6pt];
    \node at (\ang:.44) {$\name$};
  }
}
\begin{scope}
  \draw[boundary] (0,0) circle[radius=.7];
  \strand{astrand}{250}{210}{210}{a}{o(a)}
  \strand{astrand}{290}{250}{250}{a}{o(a)}
  \strand{bstrand}{250}{-30}{330}{b}{}
  \node[text=bcolor] at (0,1.25) {$T o(b)$};
  \strand{bstrand}{290}{290}{290}{b}{T o(b)}
  \marks
  \node at (0,-2.45) {$aabb,\quad\epsilon=1$};
\end{scope}
\begin{scope}[xshift=4.4cm]
  \draw[boundary] (0,0) circle[radius=.7];
  \strand{astrand}{250}{290}{290}{a}{o(a)}
  \strand{astrand}{290}{330}{330}{a}{o(a)}
  \strand{bstrand}{250}{250}{250}{b}{T^{-1}o(b)}
  \strand{bstrand}{290}{570}{210}{b}{}
  \node[text=bcolor] at (0,1.25) {$T^{-1}o(b)$};
  \marks
  \node at (0,-2.45) {$bbaa,\quad\epsilon=-1$};
\end{scope}
\begin{scope}[xshift=8.8cm]
  \draw[boundary] (0,0) circle[radius=.7];
  \strand{astrand}{250}{250}{250}{a}{o(a)}
  \strand{astrand}{290}{290}{290}{a}{o(a)}
  \strand{bstrand}{250}{210}{210}{b}{o(b)}
  \strand{bstrand}{290}{330}{330}{b}{o(b)}
  \marks
  \node at (0,-2.45) {$baab,\quad\epsilon=0$};
\end{scope}
\begin{scope}[xshift=13.2cm]
  \draw[boundary] (0,0) circle[radius=.7];
  \strand{astrand}{250}{210}{210}{a}{o(a)}
  \strand{astrand}{290}{330}{330}{a}{o(a)}
  \strand{bstrand}{250}{250}{250}{b}{o(b)}
  \strand{bstrand}{290}{290}{290}{b}{o(b)}
  \marks
  \node at (0,-2.45) {$abba,\quad\epsilon=0$};
\end{scope}
\end{tikzpicture}%
}
\caption{$o(a)$ is blue and $T^\epsilon o(b)$ is orange.}
\label{F:four-lift-cases}
\end{figure}

Every vertex $v$ in $\cQ_\ell$ has the form $T^i o(p(v))$ for a unique integer $i$, so $\langle T \rangle$ acts simply transitively on the fiber of $p$ over any vertex. 

Note that $v$ and $T^i(v), i\neq 0,$ are never adjacent, as is illustrated in \cref{F:boundary-half-twist-powers}. Thus transitivity implies in particular that  distinct vertices in the same fiber of $p$ cannot be adjacent.

\begin{figure}[htbp]
\centering
\resizebox{0.6\linewidth}{!}{%
\begin{tikzpicture}[scale=2,line cap=round,line join=round]
  \colorlet{arcblue}{blue!65!cyan!80!black}
  \colorlet{arcorange}{orange!85!red!85!black}
  \foreach \power/\shift/\heading in
    {1/0/{T(a)},2/2.7/{T^2(a)},3/5.4/{T^3(a)}}{%
    \begin{scope}[xshift=\shift cm]
      \draw[black!65,fill=black!2,line width=.7pt]
        (0,0) circle[radius=1];
      \draw[arcblue,line width=1.25pt] (0,-1) -- (0,1);
      \ifcase\power\relax
      \or
        \draw[arcorange,line width=1.25pt]
          (-0.000000,1.000000)
          .. controls (-0.003125,0.979167) and (-0.067069,0.961296) .. (-0.162715,0.923316)
          .. controls (-0.258362,0.885336) and (-0.386507,0.823173) .. (-0.502187,0.716758)
          .. controls (-0.617868,0.610342) and (-0.717829,0.458503) .. (-0.760282,0.287711)
          .. controls (-0.802735,0.116918) and (-0.785699,-0.068790) .. (-0.717845,-0.219715)
          .. controls (-0.649992,-0.370640) and (-0.534759,-0.483921) .. (-0.418589,-0.546812)
          .. controls (-0.302418,-0.609704) and (-0.188085,-0.624525) .. (-0.105719,-0.617687)
          .. controls (-0.023353,-0.610849) and (0.028194,-0.585054) .. (0.045635,-0.562985)
          .. controls (0.054355,-0.551951) and (0.053003,-0.541667) .. (0.053833,-0.531250)
          .. controls (0.054663,-0.520833) and (0.055469,-0.510417) .. (0.056250,-0.500000)
          .. controls (0.068750,-0.333333) and (0.075000,-0.166667) .. (0.075000,0.000000)
          .. controls (0.075000,0.166667) and (0.068750,0.333333) .. (0.056250,0.500000)
          .. controls (0.055469,0.510417) and (0.054663,0.520833) .. (0.053833,0.531250)
          .. controls (0.053003,0.541667) and (0.049951,0.552315) .. (0.056899,0.561958)
          .. controls (0.070797,0.581244) and (0.118558,0.598802) .. (0.194450,0.595737)
          .. controls (0.270343,0.592673) and (0.375148,0.566357) .. (0.478534,0.495202)
          .. controls (0.581921,0.424048) and (0.681230,0.306096) .. (0.734291,0.156184)
          .. controls (0.787352,0.006272) and (0.791200,-0.172818) .. (0.740754,-0.334798)
          .. controls (0.690307,-0.496779) and (0.587552,-0.638072) .. (0.472996,-0.736349)
          .. controls (0.358439,-0.834625) and (0.234974,-0.891142) .. (0.144797,-0.926295)
          .. controls (0.054620,-0.961448) and (-0.003125,-0.979167) .. (0.000000,-1.000000);
      \or
        \draw[arcorange,line width=1.25pt]
          (0.000000,-1.000000)
          .. controls (0.001563,-0.989583) and (0.033465,-0.980207) .. (0.088419,-0.964718)
          .. controls (0.143374,-0.949228) and (0.221835,-0.926950) .. (0.311942,-0.884127)
          .. controls (0.402049,-0.841305) and (0.503898,-0.777068) .. (0.596211,-0.682643)
          .. controls (0.688523,-0.588218) and (0.770525,-0.462926) .. (0.816401,-0.315315)
          .. controls (0.862277,-0.167703) and (0.870725,0.001864) .. (0.827856,0.164424)
          .. controls (0.784987,0.326985) and (0.690245,0.480963) .. (0.557013,0.592066)
          .. controls (0.423781,0.703170) and (0.253162,0.769882) .. (0.081869,0.777498)
          .. controls (-0.089425,0.785114) and (-0.259461,0.733712) .. (-0.392596,0.639879)
          .. controls (-0.525730,0.546046) and (-0.621007,0.411363) .. (-0.667036,0.270147)
          .. controls (-0.713065,0.128930) and (-0.710531,-0.017338) .. (-0.673988,-0.141281)
          .. controls (-0.637445,-0.265223) and (-0.568202,-0.366610) .. (-0.490369,-0.438208)
          .. controls (-0.412536,-0.509806) and (-0.326832,-0.552326) .. (-0.250954,-0.574226)
          .. controls (-0.175076,-0.596127) and (-0.108928,-0.598158) .. (-0.059408,-0.592763)
          .. controls (-0.009888,-0.587368) and (0.023421,-0.574910) .. (0.039995,-0.563414)
          .. controls (0.056569,-0.551918) and (0.053003,-0.541667) .. (0.053833,-0.531250)
          .. controls (0.054663,-0.520833) and (0.055469,-0.510417) .. (0.056250,-0.500000)
          .. controls (0.068750,-0.333333) and (0.075000,-0.166667) .. (0.075000,0.000000)
          .. controls (0.075000,0.166667) and (0.068750,0.333333) .. (0.056250,0.500000)
          .. controls (0.055469,0.510417) and (0.054663,0.520833) .. (0.053833,0.531250)
          .. controls (0.053003,0.541667) and (0.047764,0.552647) .. (0.062523,0.561361)
          .. controls (0.077283,0.570074) and (0.108618,0.577033) .. (0.154932,0.575233)
          .. controls (0.201245,0.573433) and (0.262875,0.562481) .. (0.331818,0.531611)
          .. controls (0.400761,0.500741) and (0.477038,0.449242) .. (0.543019,0.370968)
          .. controls (0.609000,0.292695) and (0.663961,0.187046) .. (0.685744,0.063058)
          .. controls (0.707526,-0.060931) and (0.694934,-0.202942) .. (0.636466,-0.335897)
          .. controls (0.577998,-0.468853) and (0.473123,-0.591325) .. (0.335213,-0.671721)
          .. controls (0.197303,-0.752116) and (0.027354,-0.789025) .. (-0.139725,-0.769209)
          .. controls (-0.306805,-0.749393) and (-0.469204,-0.672897) .. (-0.593028,-0.555989)
          .. controls (-0.716851,-0.439082) and (-0.801151,-0.283243) .. (-0.835186,-0.121838)
          .. controls (-0.869222,0.039567) and (-0.853593,0.205091) .. (-0.803079,0.347849)
          .. controls (-0.752564,0.490606) and (-0.668401,0.610317) .. (-0.575762,0.699976)
          .. controls (-0.483122,0.789636) and (-0.382702,0.849920) .. (-0.294755,0.890005)
          .. controls (-0.206808,0.930089) and (-0.131209,0.950806) .. (-0.079225,0.965516)
          .. controls (-0.027242,0.980226) and (0.001562,0.989583) .. (-0.000000,1.000000);
      \or
        \draw[arcorange,line width=1.25pt]
          (-0.000000,1.000000)
          .. controls (-0.001563,0.989583) and (-0.048840,0.981504) .. (-0.130112,0.959984)
          .. controls (-0.211385,0.938464) and (-0.328099,0.901594) .. (-0.452721,0.820995)
          .. controls (-0.577343,0.740396) and (-0.709418,0.613047) .. (-0.794823,0.435575)
          .. controls (-0.837525,0.346839) and (-0.868141,0.246304) .. (-0.879829,0.139123)
          .. controls (-0.891517,0.031942) and (-0.884106,-0.081828) .. (-0.853604,-0.193117)
          .. controls (-0.823102,-0.304406) and (-0.769376,-0.413043) .. (-0.693614,-0.507750)
          .. controls (-0.617851,-0.602457) and (-0.520038,-0.682984) .. (-0.407685,-0.739036)
          .. controls (-0.295331,-0.795088) and (-0.168586,-0.826427) .. (-0.040291,-0.827480)
          .. controls (0.088005,-0.828533) and (0.217568,-0.799182) .. (0.333518,-0.741331)
          .. controls (0.449468,-0.683480) and (0.551487,-0.597203) .. (0.627275,-0.492225)
          .. controls (0.703063,-0.387246) and (0.752400,-0.263823) .. (0.769711,-0.136934)
          .. controls (0.787022,-0.010044) and (0.772282,0.119970) .. (0.728517,0.237505)
          .. controls (0.684751,0.355040) and (0.612139,0.459811) .. (0.521077,0.540421)
          .. controls (0.430015,0.621032) and (0.320804,0.677363) .. (0.207468,0.705307)
          .. controls (0.094133,0.733250) and (-0.023034,0.732882) .. (-0.130958,0.707648)
          .. controls (-0.238882,0.682414) and (-0.337390,0.632528) .. (-0.417925,0.566711)
          .. controls (-0.498460,0.500895) and (-0.561006,0.419392) .. (-0.602947,0.332679)
          .. controls (-0.644888,0.245966) and (-0.666332,0.154222) .. (-0.669847,0.066436)
          .. controls (-0.673362,-0.021350) and (-0.659108,-0.105105) .. (-0.632741,-0.179238)
          .. controls (-0.580007,-0.327504) and (-0.480272,-0.434375) .. (-0.381503,-0.497161)
          .. controls (-0.282734,-0.559948) and (-0.185741,-0.581376) .. (-0.112880,-0.584940)
          .. controls (-0.040019,-0.588504) and (0.009915,-0.575588) .. (0.034352,-0.563786)
          .. controls (0.058788,-0.551984) and (0.053003,-0.541667) .. (0.053833,-0.531250)
          .. controls (0.054663,-0.520833) and (0.055469,-0.510417) .. (0.056250,-0.500000)
          .. controls (0.068750,-0.333333) and (0.075000,-0.166667) .. (0.075000,0.000000)
          .. controls (0.075000,0.166667) and (0.068750,0.333333) .. (0.056250,0.500000)
          .. controls (0.055469,0.510417) and (0.054663,0.520833) .. (0.053833,0.531250)
          .. controls (0.053003,0.541667) and (0.045589,0.553077) .. (0.068141,0.560706)
          .. controls (0.090693,0.568335) and (0.138437,0.572952) .. (0.206423,0.558826)
          .. controls (0.274409,0.544700) and (0.363597,0.510373) .. (0.449768,0.436375)
          .. controls (0.535938,0.362377) and (0.618051,0.246219) .. (0.650632,0.095733)
          .. controls (0.666923,0.020490) and (0.670566,-0.062615) .. (0.656736,-0.147672)
          .. controls (0.642905,-0.232730) and (0.611457,-0.319658) .. (0.560818,-0.399629)
          .. controls (0.510180,-0.479600) and (0.440264,-0.552435) .. (0.354550,-0.608373)
          .. controls (0.268836,-0.664311) and (0.167359,-0.703124) .. (0.059084,-0.717234)
          .. controls (-0.049190,-0.731345) and (-0.164082,-0.720565) .. (-0.272774,-0.682711)
          .. controls (-0.381466,-0.644857) and (-0.483676,-0.579878) .. (-0.566283,-0.492849)
          .. controls (-0.648890,-0.405821) and (-0.711617,-0.296877) .. (-0.745350,-0.177758)
          .. controls (-0.779084,-0.058639) and (-0.783672,0.070372) .. (-0.757330,0.194055)
          .. controls (-0.730987,0.317737) and (-0.673758,0.435769) .. (-0.592018,0.534110)
          .. controls (-0.510278,0.632451) and (-0.404251,0.710870) .. (-0.286397,0.760778)
          .. controls (-0.168542,0.810686) and (-0.039165,0.832029) .. (0.087282,0.823850)
          .. controls (0.213729,0.815670) and (0.336985,0.778095) .. (0.444975,0.717201)
          .. controls (0.552966,0.656308) and (0.645563,0.572330) .. (0.716053,0.475582)
          .. controls (0.786542,0.378834) and (0.834949,0.269552) .. (0.860671,0.158678)
          .. controls (0.886394,0.047804) and (0.889564,-0.064506) .. (0.874451,-0.169671)
          .. controls (0.859338,-0.274836) and (0.826106,-0.372810) .. (0.781593,-0.458890)
          .. controls (0.692568,-0.631051) and (0.560119,-0.752901) .. (0.436731,-0.829611)
          .. controls (0.313342,-0.906322) and (0.199333,-0.940825) .. (0.120962,-0.961180)
          .. controls (0.042590,-0.981534) and (-0.001562,-0.989583) .. (0.000000,-1.000000);
      \fi
      \fill (0,1) circle[radius=.018] node[above=3pt] {$N$};
      \fill (0,-1) circle[radius=.018] node[below=3pt] {$S$};
      \fill (-.3,0) circle[radius=.018];
      \fill (.3,0) circle[radius=.018];
      \node[text=arcblue] at (-.13,.28) {$a$};
      \node[text=arcorange] at (0,-1.45) {$\heading$};
    \end{scope}
  }
\end{tikzpicture}%
}
\caption{An arc $a\in\cQ_2$ and some of its twists.}
\label{F:boundary-half-twist-powers}
\end{figure}

Combining simple transitivity with the uniqueness of $j$ above, we see that for any vertex $v$ of $\cQ_\ell$, and any edge containing $p(v)$, there is a unique lift of this edge containing $v$. We conclude that $p$ is a covering map. Since $\langle T\rangle$ acts simply transitively on fibers and preserves adjacency, we see that it acts by Deck transformations and that the cover is regular. When $\ell\geq 3$ the cover is connected, so a Deck transformation is determined by its value at one vertex and we see that $\langle T\rangle$ is the full Deck group.
\end{proof}

\begin{remark}
Because $T$ exchanges $N$ and $S$, it might be thought of as (slightly) outside the usual Artin group framework.
\end{remark}

Now assume $\ell\geq 3$. Like every regular cover, there is an associated monodromy homomorphism from the fundamental group of the base to the Deck group. This map measures the difference between start and endpoints of lifts of loops. In this case the Deck group, being $\bZ$, is Abelian, so the monodromy map is defined on unbased oriented loops. Filling in triangles in $\cR_\ell$ gives a simply connected space, by the same techniques that show polar arc complexes are contractible.
%
%
So the monodromy map is entirely determined by its values on oriented 3-cycles in $\cR_\ell$. 
 Suppose $a,b,c$ are the vertices of an oriented 3-cycle in $\cR_\ell$; we consider them as pairwise disjoint arcs. Their cyclic order at NS, read counterclockwise, must be one of the following possibilities (the third Catalan number is 5): 
$$aabbcc,\, aaccbb,\, aabccb, \, aacbbc,\, 
abbacc.$$
\begin{lemma}\label{L:monodromy} 
The monodromy homomorphism has value $1$ for oriented 3-cycles fitting the $aabbcc$ pattern, $-1$ for triangles fitting the $aaccbb$ pattern, and 0 for the triangles fitting the other 3 patterns.
\end{lemma}
This can be checked using the proof of \cref{L:RegCover}. For example, if, reading counterclockwise from $C$, we have the pattern $aabbcc$, then the proof of \cref{L:RegCover} gives that $o(a)$ is disjoint from $To(b)$, and $o(b)$ is disjoint from $To(c)$, and $o(c)$ is disjoint from $T^{-1} o(a)$, from which it follows that $o(a)$ to $To(b)$ to $T^{2}o(c)$ to $T o(a)$ is a lift of the oriented cycle $a$ to $b$ to $c$ to $a$. Although the analysis here depends on a choice of $C$, the monodromy only depends on the oriented 3-cycle.  

\begin{remark}\label{R:ellthreetriangles}
If $\ell=3$, the $aabccb, aacbbc$, and $abbacc$ cases do not occur. Indeed, when $\ell=3$ there is a unique oriented 3-cycle up to reversing orientation and up to the mapping class group. It consists of three arcs that loop around the three different  marked points other than $NS$. 
\end{remark}

\subsection{Coloring polar arcs}\label{SS:Coloring}

Since $k=1,2$ are somewhat degenerate, we assume $k\geq 3$ for simplicity.  

Filling in the north and south poles gives a $k$-times punctured sphere, and there is a unique homomorphism from the first homology of that $k$-times punctured sphere to $\bZ/k$ that sends each positively oriented loop around a puncture to $[1]\in \bZ/k$. Arbitrarily fixing one polar arc $v_0$ gives a way of coloring the vertices of $\cP_{k+2}$ by elements of $\bZ/k$, where we color the vertex $v$ with the image of $v\cup v_0$ in $\bZ/k$ via the map just described. Note that $v \cup v_0$ is a closed loop (not always simple), so it makes sense to consider its homology class if we orient it (arbitrarily) to follow $v$ from $N$ to $S$ and then follow $v_0$ from $S$ back to $N$.

If $c\colon \cP_{2+k}^{(0)} \to \bZ/k$ denotes the map that sends each vertex to its color, and $g\in \MCG_{0,k+2}^{\{N,S\}}$, then  
$$c(gv)=\varepsilon(g)c(v)+c(gv_0),$$
where $\varepsilon(g)$ is 1 if $g$ fixes $N$ and $S$ pointwise and $-1$ if it exchanges them. Thus the action of $\MCG_{0,k+2}^{\{N,S\}}$ on $\cP_{2+k}$ induces an action on $\bZ/k$ via the dihedral group of order $2k$. 

Let the points $X_i, i=1, \ldots, k$ be arranged in cyclic order around the equator of the sphere, and let $\sigma_i$ be the half twist about the equator arc from $X_i$ to $X_{i+1}$. So $\sigma_i$ exchanges $X_i$ and $X_{i+1}$. (For concreteness, let us say that our Dehn twists are right Dehn twists.) The induced action of each $\sigma_i$ on $\bZ/k$ is trivial, so all the $\sigma_i$ act via color preserving automorphisms of $\cP_{2+k}$. 

The transitivity part of \cref{L:RegCover} and the fact that $\cP_{2+k}$ is strongly connected together can be used to prove that the group $\langle \sigma_i \rangle$ generated by the $\sigma_i$ acts transitively on the set of  maximal simplices of $\cP_{2+k}$. Any mapping class in $\MCG_{0,2+k}^{\{N,S\}}$ which fixes both $N$ and $S$ individually and which pointwise stabilizes a maximal simplex is trivial. 
%
%
Because each maximal simplex includes each color, any element of $\MCG_{0,2+k}^{\{N,S\}}$ which acts trivially on the set of colors and sends a maximal simplex to itself must be the identity. 
In particular, because $\langle \sigma_i \rangle$ preserves colors, one can thus prove that $\langle \sigma_i \rangle$ acts simply transitively on the set of maximal simplices of $\cP_{2+k}$, and that $\langle \sigma_i \rangle$ is exactly the subgroup of $\MCG_{0,2+k}^{\{N,S\}}$ which fixes each color. 
%
%

Because $\langle \sigma_i \rangle$ is the kernel of the action on colors it is normal, and it follows readily that $\MCG_{0,2+k}^{\{N,S\}}$ is the semi-direct product of $\langle \sigma_i \rangle$ and the dihedral group of order $2k$. 
%
%
%
%

Our coloring corresponds to the type function in \cite[Section 4]{HaettelLattices}.

\subsection{Artin groups}

Fix $k\geq 3$. The affine Artin group $A(\tilde{A}_{k-1})$ is the group with presentation 
$$\langle s_1, \ldots, s_k \,|\, s_i s_{i+1} s_i = s_{i+1} s_i s_{i+1}  \text{ for } i=1, \ldots, k,\, s_is_j=s_js_i  \text{ for } i \neq j\pm 1\rangle,$$
where indices are taken mod $k$. 

The assignment $s_i \mapsto \sigma_i$ extends to an isomorphism from $A(\tilde{A}_{k-1})$ to $\langle \sigma_i \rangle$ \cite[Figure 3]{CharneyCrisp}. (This can be proven from the discussion above because $\cP_{2+k}$ is simply connected.) 
 %
 %
 Going forward, we identify $A(\tilde{A}_{k-1})$ with its image  $\langle \sigma_i \rangle$ in $\MCG_{0,k+2}^{\{N,S\}}$.

As observed in \cite[Proposition 5.10]{HaettelHuang}, the polar arc complex $\cP_{2+k}$ is the Artin complex of $A(\tilde{A}_{k-1})$, and its barycentric subdivision is the modified Deligne complex initially defined in \cite{CharneyDavis}.

Consider  the $k=3$ case, which is what is used in our analysis. In this case the polar arc complex $\cP_{5}$ is a triangle complex, and we metrize it so that the triangles become equilateral triangles of edge length 1. In light of the discussion above, the following is a special case of \cite{CharneyDavis}. 

\begin{proposition}\label{P:CAT0}
$\cP_{5}$ is $\CAT(0)$.
\end{proposition}

Our analysis will not rely on the Artin group point of view; of the results just mentioned, we will only use \cref{P:CAT0}, and we will shortly give a proof of it. 

\begin{remark}
More generally, one equips $\cP_{2+k}$ with the Moussong metric; already for $\cP_6$ it does not give all edges equal length.
We note in passing that, keeping in mind \cite[Proposition 5.10]{HaettelHuang}, \cite[Corollary 5.6]{Charney} gives that $\cP_{6}$ is $\CAT(0)$.  
%
%
A special case of \cite[Conjecture 3]{CharneyDavis} suggests that $\cP_{2+k}$ should be $\CAT(0)$ for all $k$, but this is open starting with $\cP_7$.  See \cite[Theorem 9.14]{Haettel} for a result in the direction of $\CAT(0)$ valid for all $\cP_{2+k}$, but note that it uses a different metric. 
\end{remark}

\subsection{The five times punctured sphere}\label{SS:five}

From now on we restrict attention to $k=3$, and for notational simplicity we make the following definitions: 
$$ \cP =\cP_5,\,\,\,\,\,\,\,\, X=X_1,\,\, Y=X_2,\,\, Z=X_3,\,\,\,\,\,\, \,\,a=\sigma_1,\,\, b=\sigma_2,\,\, c=\sigma_3.$$
So $\cP$ is a triangle complex. 

Consider a vertex $v$ of $\cP$. Then we have $\Lk(v) = \cQ_3$. Note that here $\Lk(v)$ is a 1-dimensional simplicial complex, and so we don't have to distinguish between it and its 1-skeleton. We can be a bit more specific about the results of the previous section using the following. 

\begin{lemma}
$\cR_3$ is isomorphic to the Farey graph $\cF$. 
\end{lemma}

This can be checked directly, or one can use the isomorphism between $\cF$ and the curve graph of the 4-times punctured sphere. There is an isomorphism from $\cR_3$ to that curve graph given by sending each arc to the curve disjoint from it (all up to isotopy). 

Thus we can now consider $p$ as a map to $\cF$. Because of \cref{R:ellthreetriangles}, we can pick a planar embedding of $\cF$ such that we get the following. 

\begin{corollary}\label{C:p}
For any vertex $v$ of $\cP$, 
the monodromy of $p\colon \Lk(v)\to \cF$ is given by signed area. 
\end{corollary}

So, the monodromy of a triangle traversed in counterclockwise orientation is fixed to be 1.

Now that we have described the links of vertices in $\cP$, as covers of $\cF$, we move on to the links of edges. 

\begin{lemma}
If $v$ and $w$ are adjacent vertices in $\cP$, then  $\Lk(v)\cap \Lk(w)$ is a countably infinite set of vertices with no edges. The group generated by the half Dehn twist of the unique essential non-peripheral curve disjoint from $v$ and $w$ acts simply transitively on $\Lk(v)\cap \Lk(w)$.
\end{lemma}

This follows immediately from \cref{SS:Covers}, since $\Lk(v)\cap \Lk(w)$ is isomorphic to $\cQ_2$. 
%
%
The conclusion is that along each edge of $\cP$ we see a $\bZ$'s worth of triangles; one might describe this as a ``book'', with the triangles being the ``pages''. 

A consequence of \cref{C:p} is $\Lk(v)$ has girth $6$, since the shortest zero signed area immersed loop in the Farey graph has length 6. Since $\cP$ is a simply connected complex of equilateral triangles, \cref{P:CAT0} follows using \cite[pages 206-207]{BridsonHaefliger}.

%
%


\subsection{Isometries of \texorpdfstring{$\CAT(0)$}{CAT(0)} spaces}

Fix an isometry $F$ of a complete $\CAT(0)$ space. Its translation distance is $|F| = \inf_x d(x,F(x))$, and its minset is $$\Min(F)=\{x : d(x,F(x)) = |F|\}.$$ The isometry $F$ is called semisimple if the minset is nonempty. A semisimple isometry $F$ is called elliptic if $|F|=0$ and otherwise it is called hyperbolic. When nonempty, the minset is complete and convex; intersects every complete, convex $F$-invariant set; and commuting isometries preserve each other's minsets.  See \cite[page 229]{BridsonHaefliger}. 

If $F$ is hyperbolic, then its minset is equivariantly isometric to a space of the form $Y\times \bR$, with $F$ acting trivially on $Y$ and by non-zero translation by $|F|$ on $\bR$. The lines $\{y\}\times \bR$ are called the axes of $F$, and are the geodesics on which $F$ acts via translation. See \cite[page 231]{BridsonHaefliger}. 

If $\Gamma$ is a group of cellular isometries of a $\CAT(0)$ polyhedral complex with finitely many shapes, then all isometries of $\Gamma$ are semisimple, and  moreover 
$$\{|F| : F\in\Gamma\}\subset \bR$$ is discrete  \cite{BridsonSS}. The precise definitions of ``cellular isometry'' and ``polyhedral complex with finitely many shapes'' are not important here, since we need only that this result applies to the $\MCG_{0,5}^{\{N,S\}}$ action on $\cP$. Indeed, $\cP$ can be built from only one shape, namely the equilateral triangle, and the action is by cellular isometries since it is simplicial.

We can now note the following, which is a variant of  \cite[Proof of Theorem A]{MartinPrzytyckiAbelianSubgroups}. 

\begin{theorem}\label{T:Z2ofIsometries}
Suppose $\Gamma$ acts via cellular isometries on a $\CAT(0)$ polyhedral complex $\cP$ with finitely many shapes. Suppose $F\in \Gamma$ acts hyperbolically, and is contained in a subgroup $A$ of $\Gamma$ with $A\simeq \bZ^2$. Then one of the following holds. 
\begin{enumerate}
\item\label{C1} $\cP$ contains an $F$-invariant isometrically embedded $\bR^2$, on which $F$ acts by translation.
\item\label{C2} There is an elliptic $G\in A$ such that $\langle F,G\rangle  \simeq \bZ^2$ and such that the fixed-point set of $G$ contains an axis for $F$. 
\end{enumerate}
\end{theorem}

\begin{proof} 
The version of the Flat Torus Theorem in \cite[page 254]{BridsonHaefliger} gives an  isometrically embedded $\bR^k$, which is $A$-invariant and on which $A$ acts cocompactly by translations. It also gives that $k\leq 2$, and since $F$ is hyperbolic we get $k\geq 1$.

If $k=2$ we get \eqref{C1} and if $k=1$ discreteness of the set of translations implies that the action of $A$ on the isometrically embedded $\bR^1$ has non-trivial kernel, giving \eqref{C2}. 
\end{proof}

\subsection{A result of Martin and Przytycki}

Our key tool will be the relevant case of \cite[Theorem A]{MartinPrzytyckiAbelianSubgroups}. For the convenience of the reader, we give a self-contained exposition of what this result says in the relevant case, adapted to our notation and point of view.  

\begin{definition}
Let $\beta$ be an equator-equator arc. The fixed point set $\Fix(T_\beta)$ of the half-twist about $\beta$ is called the standard tree associated to $\beta$. A subset of $\cP$ is called a standard tree if it arises in this way. 
\end{definition}

Like the fixed point set of any isometry of a $\CAT(0)$ space, $\Fix(T_\beta)$ is convex and connected. The vertices contained in the fixed point set of any positive power of $T_\beta$ correspond to polar arcs disjoint from $\beta$, and it follows that $\Fix(T_\beta)$ is the subcomplex spanned by such arcs. This subcomplex is 1-dimensional, so because it is convex it is indeed a tree. 

The terminology ``standard tree'' comes from the Artin group literature \cite[Definition 4.1]{MartinPrzytycki}, and some of the associated results date back to \cite{Crisp}. See also \cite[Section 2.2]{Vaskou}.

\begin{proposition}\label{P:MinSet}
Suppose $F\in \MCG_{0,5}^{\{N,S\}}$  acts hyperbolically on $\cP$ and is reducible as a mapping class.
Then, after possibly replacing $F$ with a positive power, one of the following holds. 
\begin{enumerate}
\item\label{P1} There is an $F$-invariant isometrically embedded $\bR^2$ on which $F$ acts by translation.
\item\label{P2} $F$ has an axis that is contained in a standard tree.
\end{enumerate}
\end{proposition}

Given \cite[Proposition 5.10]{HaettelHuang}, this is a special case of \cite[Theorem A]{MartinPrzytyckiAbelianSubgroups}. For the convenience of the reader, we provide a proof. 

\begin{proof}
Because $F$ is reducible as a mapping class, after replacing $F$ with a positive power we can assume $F$ is contained in a subgroup $A$ of $\MCG_{0,5}^{\{N,S\}}$ isomorphic to $\bZ^2$. We can thus apply \cref{T:Z2ofIsometries}. 

If conclusion \eqref{C1} of \cref{T:Z2ofIsometries} holds we get conclusion \eqref{P1} of the proposition. If conclusion \eqref{C2} of \cref{T:Z2ofIsometries} holds we get an elliptic $G\in A$ with $\langle F, G\rangle \simeq \bZ^2$, and the fixed point set of $G$ contains an axis for $F$. Since points on the interior of triangles have finite stabilizers, this axis lies in $\cP^{(1)}$, and in particular $G$ fixes edges. The pointwise stabilizer of an edge in $\cP$ is generated by an equator-equator half-twist $T_\beta$, so we get that $G$ has the form $G=T_\beta^i$ for some $i\neq 0$. 
Since $\Fix(T_\beta^i) = \Fix(T_\beta)$ for $i\neq 0$ we get conclusion \eqref{P2} of the proposition. 
\end{proof}

%
%

\section{The soft criterion for convex cocompactness}

We now give a criterion for convex cocompactness that is ``soft'' in that it is conceptual; later we give a combinatorial consequence whose assumptions can be checked from the labeling. 

\begin{theorem}\label{T:softcriterion}
Suppose $\cC\subset \cP$ is closed, convex, and nonempty, and suppose $H$ is a subgroup of $MCG_{0,5}^{\{N,S\}}$ that leaves $\cC$ invariant and acts properly and cocompactly on $\cC$. Suppose additionally that 
\begin{enumerate}
\item\label{A:NoFlat} $H$ is a hyperbolic group, 
%
%
\item\label{A:NoStrip} $\cC$ does not have any $h$-invariant exterior strips, for any infinite order $h\in H$, and 
\item\label{A:NoBadGeodesic} $\cC$ does not contain any $h$-invariant geodesic contained in a standard tree, for any infinite order $h\in H$.
%
%
\end{enumerate}
Then $H$ is convex cocompact. 
\end{theorem}

Here an exterior strip is defined to be an isometrically embedded copy of $[0,\epsilon]\times \bR$, for some $\epsilon>0$, whose intersection with $\cC$ is exactly the geodesic $\{0\}\times \bR$. By default, when we discuss a geodesic we mean a bi-infinite geodesic.

%
%

\begin{proof}
By the main result of \cite{BestvinaBrombergKentLeininger}, it suffices to show that $H$ is undistorted and purely pseudo-Anosov, and this is what we will do. By definition, purely pseudo-Anosov means  that every infinite order element is pseudo-Anosov.

Because $H$ acts properly and cocompactly on $\cC$, and because $\cC$ is convex, 
the orbit maps for $H$ on $\cP$ are quasi-isometric embeddings. This implies that $H$ is undistorted. Since every isometry of $\cP$ is semisimple, this also implies that every infinite order element of $H$ acts hyperbolically on $\cP$. 

Suppose in order to find a contradiction that $h\in H$ is infinite order and is not pseudo-Anosov. \cref{P:MinSet} gives that, possibly after replacing $h$ with a positive power, one of the following holds. 
\begin{enumerate}
\item There is an $h$-invariant isometrically embedded $\bR^2$ on which $h$ acts by translation.
\item $h$ has an axis contained in a standard tree. 
\end{enumerate}

First assume there is an $h$-invariant isometrically embedded $\bR^2$. By assumption \eqref{A:NoFlat}, this cannot be contained in $\cC$, because $\cC$ is quasi-isometric to $H$ and $H$ is hyperbolic. So it follows that $h$ has an axis $\gamma$ not contained in $\cC$. Because both $\cC$ and $\gamma$ are convex and $h$-invariant, it follows that $\gamma$ and $\cC$ are disjoint. Let $\pi_{\cC}$ denote the closest point projection to $\cC$, which is distance non-increasing and $H$-equivariant. The projection $\pi_{\cC}(\gamma)$ is another axis: equivariance and
nonexpansion bound the displacement of a projected point above by the
translation length of $h$, while the definition of translation length
bounds it below by the same number. Equality along the segments between
successive translates gives the projected axis. The Flat Strip Theorem
\cite[page 182]{BridsonHaefliger} now gives a flat strip between these axes.
It meets $\cC$ only along the projected axis, because a point in $\cC$
strictly between $x\in\gamma$ and its closest point would be closer to $x$.
This is the required exterior strip, contradicting \eqref{A:NoStrip}. 

Next assume that $h$ has an axis contained in a standard tree. This cannot lie in $\cC$ by assumption \eqref{A:NoBadGeodesic}. The argument in the previous paragraph thus gives the existence of  an exterior strip, contradicting assumption \eqref{A:NoStrip}. 
\end{proof}

\section{Specifying surface subgroups}

Let $(S, \Delta)$ denote a closed surface $S$, equipped with a triangulation $\Delta$. We allow multiple edges between the same pair of vertices, but we will assume that each pair of triangles shares at most one edge. 

Let $\Delta^*$ denote the dual graph of $\Delta$, and let $\mathbf{k}$ denote a choice of integer for each oriented edge of $\Delta^*$ such that reversing orientation negates the integer. We call any such $\mathbf{k}$ a \emph{labeling} for $(S,\Delta)$. If $A$ and $B$ are triangles of $\Delta$ sharing an edge, we let $\mathbf{k}_{A\to B}$ denote the label of the dual edge from $A$ to $B$.

\subsection{The developing map and holonomy representation}

Given an edge $e$ of $\cP$, there is a unique equator-equator curve disjoint from the polar arcs given by the two vertices of $e$. We denote the half twist in this equator-equator curve by $T_e\in \MCG_{0,5}^{\{N,S\}}$. We let $\widetilde{S}$ denote the universal cover of $S$, $S^\circ$ denote $S$ minus the vertices of the triangulation, $\widetilde{S^\circ}$ its universal cover, and $\widehat{S}$ the metric completion of $\widetilde{S^\circ}$. This completion is with respect to a lift of a path metric on $S$, and the result of completion is merely to add the missing vertices back in. 

The triangulation of $S$ lifts to a  triangulation $\widehat{\Delta}$ of $\widehat{S}$. Any labeling $\mathbf{k}$ for $(S,\Delta)$ lifts to a labeling $\widehat{\mathbf{k}}$ for $(\widehat{S}, \widehat{\Delta})$. 

\begin{lemma}\label{L:dev}
Let $(S, \Delta, \textbf{k})$ be as above.  There is a  simplicial map 
$$\dev\colon \widehat{S}\to \cP$$ that maps triangles to triangles such that if $A$ and $B$ are triangles of $\widehat{S}$ that share an edge $e_{A,B}$ then
\begin{equation}\label{E:dev}
\dev(B) = T_{\dev(e_{A,B})}^{\widehat{\mathbf{k}}_{A\to B}} (\dev(A)).
\end{equation}
This map is unique up to post-composition with elements of $\MCG_{0,5}^{\{N,S\}}$.
\end{lemma}

We call $\dev$ the \emph{developing map}. 

\begin{proof}
Fix a base triangle $A$ of $(\widehat{S}, \widehat{\Delta})$. Because the dual graph is a tree, for any other triangle $B$ there is a unique sequence of triangles 
$$A=A_0, A_1, \ldots, A_\ell=B$$
such that no triangle is repeated and such that $A_i$ and $A_{i+1}$ share an edge for each $i$. Equation \eqref{E:dev} implies
$$\dev(B) = T_{\dev(e_{A_{\ell-1},A_\ell})}^{\widehat{\mathbf{k}}_{A_{\ell-1}\to A_\ell}}
\circ
\cdots\circ
T_{\dev(e_{A_0,A_1})}^{\widehat{\mathbf{k}}_{A_0\to A_1}}
(\dev(A)),$$
and this equation can be used to define $\dev$ after arbitrarily choosing a simplicial isomorphism from the base triangle $A_0$ to a triangle of $\cP$. Since the $\MCG_{0,5}^{\{N,S\}}$ action not only acts transitively on triangles of $\cP$ but also can be used to rotate or flip a triangle the result is unique up to post composition with the action of $\MCG_{0,5}^{\{N,S\}}$. 
\end{proof}

Given a choice of developing map, the uniqueness in \cref{L:dev} and the fact that no non-identity element of $\MCG_{0,5}^{\{N,S\}}$ can pointwise fix a triangle  imply the existence of a unique group homomorphism 
$$\hol\colon \pi_1(S^\circ)\to \MCG_{0,5}^{\{N,S\}}$$
such that 
$$\dev(h x) = \hol(h) \dev(x).$$
This uses the usual trick that pre-composing a choice of developing map with a Deck transformation gives a new choice of developing map, which must differ from the original by post-composition. 

Changing  $\dev$ by post-composing with an element $\MCG_{0,5}^{\{N,S\}}$ changes $\hol$ by conjugating by the same element. We often refer to ``the'' developing map and ``the'' holonomy homomorphism when the choice involved is not of any consequence. 

\subsection{Colorings}

We say that the triangulation is colorable if it also has a partition of its vertices into three equivalence classes such that adjacent vertices are in different equivalence classes. For a connected surface, if such a partition exists it is unique. We call the partition the \emph{coloring} and the equivalence classes the \emph{colors}. 

$\widehat{\Delta}$ is always colorable, and $\Delta$ is colorable if and only if the $\pi_1(S^\circ)$ action on $\widehat{\Delta}$ sends each vertex to a vertex of the same color. A necessary but not sufficient condition for $\Delta$ to be colorable is that every vertex has even degree. 

Recall from \cref{SS:Coloring} that the Artin group $A(\tilde{A}_2)$ is exactly the subgroup of $\MCG_{0,5}^{\{N,S\}}$ that preserves each color for the coloring on $\cP$. 

\begin{lemma}
The image of $\hol$ fixes each color of $\cP$ if and only if $\Delta$ is colorable. 
\end{lemma}

\begin{proof}
If $\hol$ preserves each color of $\cP$ we can pull back the coloring to get a coloring of $\widehat{\Delta}$ that descends to $\Delta$. Conversely, if $\Delta$ is colorable then $\pi_1(S^\circ)$ preserves each color of $\widehat{\Delta}$, and equivariance implies that the image of $\hol$ acts trivially on the set of colors for $\cP$.
\end{proof}

\begin{corollary}
The image of $\hol$ is contained in $A(\tilde{A}_2)$ if and only if $\Delta$ is colorable. 
\end{corollary}

\begin{remark}\label{R:holonomyformula}
Because the only element of $A(\tilde{A}_2)$ that maps a triangle in $\cP$ onto itself is the identity, we see that in the colorable case the proof of \cref{L:dev} implicitly contains a formula for $\hol$: if $B=hA$ then 
$$\hol(h) = T_{\dev(e_{A_{\ell-1},A_\ell})}^{\widehat{\mathbf{k}}_{A_{\ell-1}\to A_\ell}}
\circ\cdots\circ
T_{\dev(e_{A_0,A_1})}^{\widehat{\mathbf{k}}_{A_0\to A_1}}
.$$
(A slight variant of this formula holds even if the colorable assumption doesn't hold, but one has to adjust by the mapping class that maps the base triangle to itself and permutes the colors in the same way as $h$.) 
\end{remark}

\subsection{Filling in punctures}
Because we wish to work with closed surfaces we need the following lemma. 

\begin{lemma}\label{L:FillIn}
Given a labeled triangulated surface $(S,\Delta,\mathbf{k})$ the following are equivalent. 
\begin{enumerate}
\item\label{devfactors} The developing map $\dev\colon \widehat{S}\to \cP$ factors through the natural map $\widehat{S}\to \widetilde{S}$. 
\item\label{holfactors} The holonomy homomorphism $\hol\colon \pi_1(S^\circ) \to \MCG_{0,5}^{\{N,S\}}$ factors through the natural map $\pi_1(S^\circ)\to \pi_1(S)$. 
\item\label{devconstantonlinks} For each vertex $v$ of $\widehat{S}$, the induced map 
$$\dev|_{\Lk(v)} \colon \Lk(v) \to \Lk(\dev(v))$$ is constant on orbits of $\Stab_{\pi_1(S^\circ)}(v)$. 
\item\label{puncturesloopstoidentity} The holonomy map sends any loop around any vertex of $S$ to the identity.  
\end{enumerate}
\end{lemma}

Any labeling that satisfies the above equivalent conditions is called \emph{permissible}.  The last two items in this list benefit from some clarification. Each vertex of $S$ defines a conjugacy class of infinite cyclic subgroup of $\pi_1(S^\circ)$, and condition \eqref{puncturesloopstoidentity} requires that the holonomy send this to the identity. Vertices in $\widehat{S}$ are stabilized by such infinite cyclic subgroups, so $\Stab_{\pi_1(S^\circ)}(v)\simeq \bZ$. 

\begin{proof}
$\eqref{holfactors} \iff \eqref{puncturesloopstoidentity}$ and  $\eqref{devfactors} \implies \eqref{devconstantonlinks}$ are clear, and $\eqref{devconstantonlinks}\implies \eqref{devfactors} $ follows because $\tilde{S}$ is the quotient of $\widehat{S}$ by the group generated by the given vertex stabilizers (and because two developing maps that agree on one triangle are equal). 

The developing map factors through $\tilde{S}$ if and only if its image is pointwise fixed by the action of $\ker(\pi_1(S^\circ)\to \pi_1(S))$. Since the pointwise stabilizer of a triangle in $\cP$ is trivial, we get
$\eqref{devfactors}\iff \eqref{holfactors}$.
\end{proof}

If the labeling is permissible, we abuse notation and denote the induced map $\tilde{S}\to \cP$ by $\dev$ and the induced homomorphism $\pi_1(S)\to \MCG_{0,5}^{\{N,S\}}$ by $\hol$. We have no further use for $\widehat{S}$ or the original $\dev$ and $\hol$, having appealed to it only as a natural setting to gradually develop the foundations for our analysis. 

\subsection{Convexity of the developing map for \texorpdfstring{$\widetilde\Delta$}{the lifted triangulation}}

Suppose that $(S,\Delta,\mathbf{k})$ is permissible, and let $\widetilde{\Delta}$ and $\widetilde{\mathbf{k}}$ denote the lifts of the triangulation and labeling to $\tilde{S}$. For each vertex $v$ of $\tilde{S}$ the developing map $\dev\colon \tilde{S} \to \cP$ induces a map $d \dev\colon \Lk(v)\to \Lk(\dev v)$; we use the notation $\mathrm{d} \dev$ to emphasize that we're considering the image as part of a link. 

The following is motivated by \cref{T:softcriterion}, keeping in mind that the image of an isometric embedding between CAT($0$) spaces must be convex. 

\begin{lemma}\label[lemma]{L:linkconvex}
    Suppose that $(S,\Delta,\mathbf{k})$ is permissible. We have that $\dev\colon \tilde{S} \to \cP$ is an isometric embedding if and only if 
    \begin{enumerate}
    \item\label{nonzero} all labels of $\mathbf{k}$ are nonzero, and 
    \item\label{piimplication} whenever $v$ is a vertex of $\widetilde{\Delta}$ and $p,q\in\Lk(v)$ we have $$d_{\Lk(v)}(p,q)\geq \pi \implies d_{\Lk(\dev v)}(\mathrm{d}\dev p,\mathrm{d}\dev q)\geq \pi.$$
    \end{enumerate}

Moreover, \eqref{piimplication} holds iff it holds when $p,q$ are vertices of $\Lk(v)$. 
\end{lemma}

\begin{proof}
A zero label corresponds to a pair of adjacent triangles in $\tilde{\Delta}$ that map to the same triangle in $\cP$, so it is clear that zero labels prevent $\dev$ from being an isometric embedding. 

So assume there are no zero labels. This implies in particular that $\Lk(v)$ maps to a non-backtracking loop in $\Lk(\dev(v))$. As remarked in \cref{SS:five}, any such loop has combinatorial length at least 6, so we get that links of $\widetilde\Delta$ are cycles of length at least $2\pi$ and that the path metric on $\widetilde{S}$ is $\CAT(0)$.

The developing map is an isometric embedding if and only if it sends unit speed geodesics to unit speed geodesics.
A geodesic in $\cP$ is a sequence of geodesic segments, each in a $2$-simplex, such that the turning angle is at least $\pi$ at every edge and vertex, see \cite[p59, p103]{BridsonHaefliger}.
In our situation, this is equivalent to the following statement: for any vertex $v$ of $\widetilde{\Delta}$ and any points $p$ and $q$ in the link $\Lk(v)$, that $d_{\Lk(v)}(p,q)\geq \pi$ implies $d_{\Lk(\dev (v))}(\mathrm{d}\dev(p),\mathrm{d}\dev(q))\geq \pi$.

For the final statement, suppose the condition holds for vertices of the
link. The link circle maps without backtracking. Its distinct vertices
have distinct images: pairs less than $\pi$ apart cannot coincide because the girth is six edges, and pairs at least $\pi$ apart cannot coincide by hypothesis.
Thus the link circle maps to an embedded circuit. A path of length
less than $\pi$ between two points of this circuit can shorten the
intrinsic distance only by leaving and reentering at distinct
vertices. The excursion between such vertices consists of at most
two edges. Its endpoints cannot be at least $\pi$ apart on the circle,
by the vertex condition. If they are less than $\pi$ apart, the shorter arc of the circle
has at most two edges, and joining it to the excursion gives a circuit
of length less than six edges. This is impossible.
\end{proof}

\begin{remark}
Note that equivariance implies that whether or not the condition holds at a vertex $v$ of $\widetilde{\Delta}$ depends only on the image of that vertex in $S$, and in particular this needs only to be checked at finitely many $v$. 
\end{remark}

\begin{remark}
As is noted in the proof of \cref{T:softcriterion},  $\dev$ being an isometric embedding implies that $\hol$ is injective and its image is undistorted. 
\end{remark}


\subsection{Reading a developed link}\label{SS:readlink}

At a vertex of a labeled surface, go once around the vertex and record the
integers on the dual edges crossed, with their signs in the direction of
travel. This is the \emph{link sequence}. The choice of a starting triangle
and a direction changes it only by cyclic permutation or by reading it
backwards and negating the entries.

Choose a starting triangle and send its edge in the link to an edge of $\cQ_3$. Suppose the current edge has endpoints $u,v\in \cQ_3$
and we cross the dual edge corresponding to $v$. The next link edge
has endpoints $v,w$, where $w$ is obtained from $u$ by applying the
indicated power from $\mathbf{k}$ of the half twist fixing $v$ (fixing the $\widetilde{\Delta}$ edge corresponding to $v$). Thus the list of integers
and the initial directed edge specify the path; no choice of generators
at the vertex is needed. In the Farey graph the half twist fixing $v$ shifts the
neighbors of $p(v)$ by one position. The sign is fixed throughout by
our convention for half twists.

When defining $\dev$, the path is developed before filling the puncture at the vertex. To see
whether the development descends, continue until the next directed edge
is supposed to be the initial one. Check first that these directed edges
agree in the Farey graph, and then that the intervening walk between
their initial endpoints has signed area zero. By \cref{C:p} its lift
returns to the same vertex of $\cQ_3$; uniqueness of an edge lift, given the initial vertex, then
returns the entire directed edge. The three vertices of the initial
triangle in $\widetilde{\Delta}$ have therefore returned with their markings, so the meridian
has trivial holonomy. By \cref{L:FillIn}, this check at every vertex is
equivalent to permissibility. We call the resulting closed path in $\cQ_3$ a \emph{link loop}.

\begin{lemma}[Comparing two lifts]\label[lemma]{L:equalityinQ}
Let $s$ be the Farey projection of an arc of a link loop. A Farey path
$q$ with the same endpoints lifts to a path between the specified
endpoints of the arc if and only if the signed area of $sq^{-1}$ is
zero.
\end{lemma}
\begin{proof}
Lift the concatenation at the specified initial vertex and apply
\cref{C:p}. Using the other arc of the loop changes the signed area by
zero.
\end{proof}

Consequently the link test in \cref{L:linkconvex} has two parts: the
link loop must be embedded, and no two vertices at least three edges
apart on the loop can be joined by an ambient path of at most two
edges. The latter test is equivalent to asking for no path of one or
two edges with distinct endpoints on the loop and interior disjoint
from it, after excluding edges of the loop itself. Indeed such a path
and the shorter arc of the loop give a circuit, and girth six ensures
that the shorter arc has at least four edges. Conversely, any shortcut
of length at most two either is such a path or contains one. We will
refer to a link loop passing this test as $\pi$-convex.

\begin{example}[The link used in the example]\label[example]{examplelinkloop}
In \cref{SS:triangledata} all three links will have, up to symmetry, the
sequence $(u,-u)$ with $u=(-3,2,-4,-2,-2,-1,-3)$.
\Cref{fig:examplelinkloop} shows the projected walk and its signed
turns. 
\begin{figure}[!t]
\centering
\includegraphics[width=\linewidth]{linkloop-richard-lettered.pdf}
\caption{The projected link loop. Follow the black arrows. The red arcs
show the turns, with clockwise turns counted positively. The thin edges
show Farey triangles used to read the turns. The auxiliary vertices
$X,Y,Z,Y',Z'$ are not on the walk.}
\label{fig:examplelinkloop}
\end{figure}
Given an initial directed Farey edge, the turns specify the
walk: move from the incoming neighbor to the outgoing neighbor by
counting signed steps in the line of neighbors. All choices of
initial directed edge are equivalent by an orientation-preserving
Farey automorphism.

Number the vertices of the lifted loop from $1$ to $14$, starting at
the vertex over $A$ whose incoming edge projects to $EA$. The successive
Farey projections are
\[
\begin{array}{c|rrrrrrrrrrrrrr}
 i &1&2&3&4&5&6&7&8&9&10&11&12&13&14\\ \hline
 p_i&A&O&A'&B'&C'&D'&E'&A'&O&A&B&C&D&E .
\end{array}
\]
The primed vertices are the reflections of their unprimed counterparts
in the Farey edge $OX$. At $O$ the neighbors $A,X,A'$ are consecutive,
so the turns at the two vertices over $O$ are $+2$ and $-2$. The two pentagons contribute
opposite signed areas, and the two joining edges are each traversed in
both directions. Thus the lift closes with its original directed edge.
The only repeated Farey vertices are at positions $(1,10),(2,9),(3,8)$;
in each case the intervening walk has absolute area three. Hence the
upstairs loop is embedded.
\end{example}

\begin{lemma}\label{L:example-shortcuts}
Let $L$ be the link loop in $\cQ_3$ of \cref{examplelinkloop}. If two
vertices of $L$ are at least three edges apart along $L$, then no path
of one or two edges in the ambient link joins them.
\end{lemma}

\begin{proof}
By \cref{L:equalityinQ}, two Farey paths with the same endpoints lift
from the same initial vertex to the same terminal vertex precisely
when the closed walk obtained by following one and reversing the other
has signed area zero. If both paths have at most two edges, this
absolute area is at most two: after deleting backtracking, a closed
walk of at most four edges is empty or is the boundary of a triangle
or quadrilateral.

If the two vertices of $L$ have the same Farey projection, a subpath
of $L$ between them projects to a closed walk of absolute area three,
by \cref{examplelinkloop}. A closed Farey walk of at most two edges
has area zero, so it cannot lift to a path joining these vertices.

For distinct projections, use the planar embedding of the Farey graph:
if two vertices lie strictly on opposite sides of a Farey edge, any
path between them passes through an endpoint of that edge. In
\cref{fig:examplelinkloop}, $AY$ separates $B,C,D,E$ from $O$ and $X$,
and $BE$ separates $C,D$ from $O$. The reflected edges give the
corresponding separations for the primed vertices.

\smallskip\noindent\emph{Both projections on the same pentagon.}
Use the subpath of $L$ that projects to consecutive sides of that
pentagon. It has at least three edges. Follow its projection and then
traverse the proposed one- or two-edge path in reverse. If the proposed
path is a single edge, or has two edges and its middle vertex is not
on the projected subpath, the resulting closed walk is a simple cycle
of nonzero signed area. Otherwise split the walk at that middle vertex. Each piece either backtracks or bounds a polygon
inside the pentagon. The polygons have the same orientation, and at
least one is nondegenerate because the subpath has at least three
edges. Thus the signed area is nonzero in either case.

\smallskip\noindent\emph{Projections on opposite pentagons.}
Any path between the two pentagons passes through $O$ or $X$ by
separation across $OX$. By separation across $AY$ and its reflection,
only $A$ and $A'$ from the respective pentagons can be adjacent to
$O$ or $X$. Thus a path of at most two edges has endpoints $A,A'$.
Both lifts of $A$ on $L$ are joined to a lift of $A'$ on $L$ by a
subpath projecting to $AOA'$. The other lift of $A'$ differs from
that endpoint by a deck transformation corresponding to signed area
$3$ or $-3$. Since two paths of at most two edges give a closed walk
of absolute area at most two, no such path can reach that other lift.

\smallskip\noindent\emph{One projection is $O$.}
Each vertex of $L$ over $A,B,E$ or their reflections is joined to one
of the two vertices over $O$ by a subpath of at most two edges. The
other vertex over $O$ differs by a deck transformation corresponding
to signed area $3$ or $-3$, and is ruled out by the same area bound.
Finally, a Farey path from $O$ to $C$ or $D$ must pass through $B$ or
$E$, neither of which is adjacent to $O$. Hence it has at least three
edges. The reflected argument applies to $C'$ and $D'$.
\end{proof}

\begin{corollary}\label{C:example-piconvex}
The link loop in $\cQ_3$ in \cref{examplelinkloop} is $\pi$-convex.
\end{corollary}

\begin{proof}
The loop is embedded by \cref{examplelinkloop}, and
\cref{L:example-shortcuts} gives the shortcut condition in
\cref{SS:readlink}.
\end{proof}

\section{The combinatorial criterion for convex cocompactness}\label{SS:concrete}

Let $(S,\Delta,\mathbf{k})$ be permissible, with $S$ closed and hyperbolic
and with no zero labels. Suppose its link loops pass the test in
\cref{SS:readlink}. Then the developing map is an isometric embedding by
\cref{L:linkconvex}. Let $\cC$ be the image of the developing map and let $H$ be the image
of the holonomy representation. To apply \cref{T:softcriterion} we must rule out periodic geodesics
in standard trees and periodic exterior strips. Both tests concern
the ways in which one can enter and leave a vertex, and how those
choices continue across a surface edge.

\subsection{The standard-tree test}

Each edge of $\cP$ belongs to a unique standard tree: the two polar
arcs cut off a twice-punctured disk, and the equator--equator arc in
that disk is unique. Two distinct directions at a vertex are in the
same standard tree if and only if their Farey projections agree.
Indeed, after cutting at the central polar arc, the equator--equator
arc determines the bounding curve of the Farey vertex. Conversely,
two vertices of $\cQ_3$ above the same Farey vertex differ by twists about the polar arc, which in particular fixes the equator--equator arc in the cut disk.

We now define a finite multigraph $W$. For each vertex $v$ of
$\Delta$, choose a lift of $v$ and partition the ends of edges at $v$
according to the Farey projections of the corresponding directions at
the lift. (An edge that is a loop at $v$ contributes two ends to this
partition.) The partition is independent of the chosen lift by
equivariance. The vertices of $W$ are the classes in these partitions,
taken separately for each $v$. For every edge of $\Delta$, put one edge
in $W$ joining the two classes that contain its ends.

\begin{proposition}\label[proposition]{P:easygraph}
There is an $h$-invariant geodesic in $\cC$ lying in a standard tree
for some infinite-order $h\in H$ if and only if $W$ contains a circuit.
\end{proposition}
\begin{proof}
A periodic geodesic in a standard tree lies in the 1-skeleton. Follow
it for one period to obtain a closed nonbacktracking walk in $W$.
Conversely repeat such a walk in both directions and lift it to $\cC$.
Each turn keeps the path in the same standard tree. Its two directions
are distinct lifts of one Farey vertex; they cannot be joined by one
or two link edges, since a two-edge return in the Farey graph backtracks.
The path is therefore locally geodesic, hence geodesic in $\cP$.
The deck transformation carrying one period to the next translates the
line, so has infinite order.
\end{proof}

\subsection{The exterior-strip test}

Let $e$ be an oriented surface edge, and choose a lift $\tilde e$ in
$\cC$. A \emph{page} of $\tilde e$ is a triangle of $\cP$ containing
$\tilde e$. Choose one such triangle $P_0$. The cyclic group generated
by the half-twist $T_{\tilde e}$ acts freely and transitively on the
pages, so each page has the form $T_{\tilde e}^{\,n}P_0$ for a unique
integer $n$. We call $n$ its page number. Let $v$ be an endpoint of $\tilde e$. The vertex of $\Lk(v)$
corresponding to $\tilde e$ is an endpoint of the link edge determined
by each page of $\tilde e$.

An \emph{exterior turn} is a directed path of three edges in the
ambient link, whose endpoints are distinct vertices of the link loop
and whose two internal vertices are off the loop. It specifies an incoming and an outgoing edge of the surface, and a
page (an ambient triangle) incident to each of those edges. See \cref{fig:exterior-turn} for a schematic.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=7.9mm,y=7.9mm,line cap=round,line join=round]
  \coordinate (E) at (2.7,-.35);
  \coordinate (F) at (-2.75,-.75);
  \coordinate (U) at (1.36,2.15);
  \coordinate (V) at (-1.62,2.15);
  \coordinate (O) at (0,0);
  \coordinate (L) at (-3.00,.82);
  \coordinate (M) at (-1.63,-1.82);
  \coordinate (B) at (-.22,-2.15);
  \coordinate (P) at (.74,-1.95);
  \coordinate (N) at (1.63,-1.43);
  \coordinate (R) at (2.82,1.05);
  \draw[gray!65] (L)--(-2.19,.60) (F)--(O)--(M) (O)--(B)
    (O)--(P) (O)--(N) (O)--(E) (R)--(2.18,.66);
  \draw[blue!48!black!68] (V)--(O)--(U);
  \draw[semithick] (F)--(M)--(B)--(P)--(N)--(E)--(R)--(1.75,1.42)
    (-1.93,1.35)--(L)--(F);
  \draw[blue!65!black,thick] (E)--(U)--(V)--(F);
\end{tikzpicture}
\caption{An exterior turn. The three blue edges form the turn, and the
black edges belong to the link loop, part of which is hidden. The turn
and the five edges along the front of the link loop form an eight-edge
circuit. The drawing is schematic.}
\label{fig:exterior-turn}
\end{figure}

The ambient link has girth six, so every embedded path of three edges
is geodesic: a shorter path with the same endpoints would give a circuit
of at most five edges. In particular, an exterior turn is geodesic and
has length $\pi$, since each link edge has length $\pi/3$. Its endpoints
are also at distance at least $\pi$ in the surface link, since a shorter
path there would be a shorter path in the ambient link.

At the vertex of $\cC$ where an exterior turn is defined, orient its
incoming edge toward the vertex and its outgoing edge away from the
vertex. The first and last edges of the turn in the link determine
pages on the incoming and outgoing edges, respectively.

We now define a directed graph $\cR$. Its vertices are the $H$-orbits
of exterior turns. Put an arrow from $[\tau]$ to $[\tau']$ if there are
representatives $\tau$ and $\tau'$ such that the outgoing edge of $\tau$
is the incoming edge of $\tau'$ as an oriented edge of $\cC$, and the
two pages on that edge are the same triangle of $\cP$.

Once the representative $\tau$ is fixed, there is at most one
representative of $[\tau']$ whose incoming edge matches, since $H$ acts
freely on the oriented edges of $\cC$. Replacing $\tau$ by an $H$-translate
translates the entire comparison by the same element.

For the page-number comparison, assume $S$ is orientable and choose an orientation and
orient each surface link as the boundary of a small oriented disk
about its vertex. At an edge germ $e$, use the preceding triangle in
that link as page zero, and let $k(e)$ be the label from the preceding
to the following triangle. Write $\bar e$ for the germ at the other
end of the same edge. For a page on this edge, let $n_e$ and
$n_{\bar e}$ be its numbers at $e$ and $\bar e$, respectively. The
orientations of the two surface links make the reference triangles
exchange roles: the preceding triangle at $\bar e$ is the following
triangle at $e$. Thus page zero at $\bar e$ is page $k(e)$ at $e$, so
\begin{equation}\label{E:pagechange}
 n_{\bar e}=n_e-k(e).
\end{equation}
In particular, the test compares two integers on a shared edge;
there is no additional matching condition at that edge.
\Cref{fig:exterior-turn-pages} illustrates the numbering at the incoming
and outgoing germs $e$ and $f$ of an exterior turn.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=9mm,y=9mm,font=\small,line cap=round,line join=round]
  \coordinate (E) at (2.7,-.35);
  \coordinate (F) at (-2.75,-.75);
  \coordinate (U) at (1.36,2.15);
  \coordinate (V) at (-1.62,2.15);
  \coordinate (O) at (0,0);
  \coordinate (L) at (-3.00,.82);
  \coordinate (M) at (-1.63,-1.82);
  \coordinate (B) at (-.22,-2.15);
  \coordinate (P) at (.74,-1.95);
  \coordinate (N) at (1.63,-1.43);
  \coordinate (R) at (2.82,1.05);
  \draw[gray!65] (L)--(-2.19,.60) (F)--(O)--(M) (O)--(B)
    (O)--(P) (O)--(N) (O)--(E) (R)--(2.18,.66);
  \draw[blue!48!black!68] (V)--(O)--(U);
  \draw[semithick] (F)--(M)--(B)--(P)--(N)--(E)--(R)--(1.75,1.42)
    (-1.93,1.35)--(L)--(F);
  \draw[blue!65!black,thick] (E)--(U)--(V)--(F);
  \draw[semithick,->] (.98,-1.810)--(1.27,-1.640);
  \draw[blue!65!black,thick,->] (.36,2.15)--(-.26,2.15);
  \fill[blue!65!black] (E) circle (1.45pt) (F) circle (1.45pt);
  \node[blue!65!black,above=2pt] at (-.02,2.15) {$\tau$};
  \node[right=3pt] at (E) {$e$};
  \node[left=3pt] at (F) {$f$};
  \draw[red!65!black,semithick,->] (E) ++(-128:.62)
    arc[start angle=-128,end angle=77,radius=5.58mm];
  \draw[red!65!black,semithick,->] (F) ++(107:.62)
    arc[start angle=107,end angle=308,radius=5.58mm];
  \node[red!65!black,right=2pt] at (3.32,-.35) {$k(e)$};
  \node[red!65!black,left=2pt] at (-3.37,-.75) {$k(f)$};
  \node[below right=1pt] at (2.16,-.89) {$0$};
  \node[left=3pt] at (-2.88,.14) {$0$};
  \draw[blue!65!black,semithick,->] (E) ++(-143:.67)
    arc[start angle=-143,end angle=-233,radius=6.03mm];
  \draw[blue!65!black,semithick,->] (F) ++(96:.92)
    arc[start angle=96,end angle=74,radius=8.28mm];
  \node[blue!65!black,left=2pt] at (2.00,-.19) {$n_e$};
  \node[blue!65!black,above=1pt] at (-2.55,.21) {$n_f$};
\end{tikzpicture}
\caption{Page numbers at the incoming germ $e$ and the outgoing germ $f$ of an exterior turn $\tau$. The black arrow orients the surface link. At each germ the preceding link edge determines page~$0$. The curved arrows from the preceding to the following link edge indicate the signed integers $k(e)$ and $k(f)$. The blue curved arrows indicate $n_e$ and $n_f$, measured from page~$0$ to the page determined by the first or last edge of the turn. The arrows do not give metric angles.}
\label{fig:exterior-turn-pages}
\end{figure}

\begin{proposition}\label[proposition]{P:exterior}
The graph $\cR$ has a directed cycle if and only if $\cC$ has an
$h$-invariant exterior strip for some infinite-order $h\in H$.
\end{proposition}
\begin{proof}
The boundary line of an exterior strip lies in the 1-skeleton of
$\cC$, since a point in the interior of a triangle of $\cC$ has
an ambient neighborhood in that triangle. At each vertex of the
line the strip gives a length-$\pi$ arc of the ambient link. Its
endpoints are vertices in the surface link, so this is a three-edge
path. Its middle directions are off the surface link: otherwise a
short initial segment in such a direction would belong to both the
strip and $\cC$. Along each edge of the line the two successive
turns use the same page. The action of $h$ on the boundary line is
a nontrivial translation, since the action on $\cC$ is free, so one
period gives a directed closed walk in $\cR$.

Conversely, repeat a cycle and lift its surface path to $\cC$.
Use the specified page on each edge. At each vertex the middle
link edge supplies the triangle between those two pages. This
defines a simplicial map of the width-$\sqrt3/2$ equilateral strip
into $\cP$. Along every interior edge the two triangles are
different: the page has two boundary vertices in $\cC$, while the
triangle between pages has just one. There are no interior
vertices. Thus the map is locally isometric on the open strip.
Straight segments in that strip map to local geodesics, hence to
geodesics in $\cP$. The map is isometric there and, by continuity,
on the closed strip. Its only intersection with $\cC$ is its
boundary line on the surface, since $\cC$ is a subcomplex and all
vertices on the far side lie outside $\cC$. The lift of one
period supplies an element of $H$ preserving the strip and
translating its boundary line.
\end{proof}

\begin{theorem}\label{T:concrete}
A permissible labeled triangulation of a closed hyperbolic surface
has faithful and convex cocompact holonomy if its labels are nonzero,
its link loops are $\pi$-convex, $W$ is a forest, and $\cR$ has no
directed cycle.
\end{theorem}
\begin{proof}
The link test gives a convex isometric development, so $H$ is
isomorphic to $\pi_1(S)$ and acts properly and cocompactly on
$\cC$. The two graph tests give the other two hypotheses of
\cref{T:softcriterion}.
\end{proof}

\begin{remark}
The graph $\cR$ can be infinite in general, but it is finite in
\cref{SS:example}. Even when $\cR$ is infinite, if $W$ is a forest
there is a finite test for whether $\cR$ has a directed cycle.
\end{remark}

%

\section{A genus-three example}\label{SS:example}

\subsection{The triangles and their labels}\label{SS:triangledata}

Take seven positively oriented triangles $P_i$ and seven negatively
oriented triangles $N_i$, with indices in $\bZ/7$. Here, orientation refers to the order of the three sides 
named $a,b,c$ around the boundary of the reference triangle. We identify the sides
of the $P_i$ with the sides of the $N_j$ via the names we have given each edge (the identifications are determined by vertex type corresponding to pairs of $a,b,c$). The three lower rows give the
labels of $\mathbf{k}$ for the dual edges leading outwards from each $P_i$ to an $N_j$; the reverse
dual edge must of course have the negation.
\[
\begin{array}{c|rrrrrrr}
 i&0&1&2&3&4&5&6\\ \hline
 a&0&1&2&3&4&5&6\\
 b&1&2&3&4&5&6&0\\
 c&2&5&6&1&0&4&3\\ \hline
 k(a_i)&-3&-2&-4&-3&1&2&-2\\
 k(b_i)&1&2&-2&-3&-2&-4&-3\\
 k(c_i)&-2&-4&2&-3&-3&-2&1
\end{array}
\]
Here $s_i$ names the quotient edge containing the $s$-side of $P_i$, for example, $k(a_i)$ will be the label for the dual edge across the $a$-side of $P_i$.

\begin{figure}[tb]
 \centering
 \resizebox{.91\linewidth}{!}{\input{ai-finish-polygon-cut.tex}}
 \caption{A cut-open view of the genus-three surface. Identify the pairs of
 boundary sides that carry the same edge name $s_i$ (where $s$ is one of $a,b,c$), we obtain a genus-three orientable surface.
 The integer in brackets is the label of $\mathbf{k}$ for the dual edge going from $P_i$ to the appropriate $N_j$. The order-three symmetry fixes each of the two green triangles setwise.}
 \label{fig:pairedexample}
\end{figure}

The $a$- and $b$-pairings give a cycle through all fourteen triangles,
so the quotient is connected. Pairings reverse the boundary
orientations. Cycling side names $a\mapsto b\mapsto c\mapsto a$ and
permuting the $P_i$ and $N_j$ indices by $(0\,6\,4)(1\,2\,5)$
and $(1\,3\,4)(2\,6\,5)$, respectively, defines a symmetry $\rho$ of
order three; this preserves the labelling integers of $\mathbf{k}$ as described in the table.

Starting at $P_3$ and crossing its $a$-side, the circuit of the
$ab$-corner crosses the edges
\begin{equation}\label{E:exampleedges}
 (a_3,b_2,a_2,b_1,a_1,b_0,a_0,b_6,a_6,b_5,a_5,b_4,a_4,b_3).
\end{equation}
For instance the first crossings are $P_3\to N_3\to P_2$.
The encountered integers are $(u,-u)$ where
\[
u=(-3,2,-4,-2,-2,-1,-3).
\]
All fourteen $ab$-corners occur in this circuit. Its two $\rho$-translates
give a single circuit at each of the other two corner types. It follows
that the quotient is a closed oriented surface, with $(V,E,F)=(3,21,14)$
and genus three. The corner types color the vertices. By symmetry
there is just one link to check, namely \cref{examplelinkloop}. That
example shows that the labeling is permissible and its link loops
are embedded and $\pi$-convex.

\subsection{Listing exterior turns}\label{SS:exampleturns}

Use the numbering of the link loop in \cref{examplelinkloop}, and
number pages at each endpoint as in \eqref{E:pagechange}.

\begin{lemma}\label{L:example-exterior-turns}
At the $ab$-vertex there are six exterior turns up to reversal, given
as follows:
\[
\begin{array}{c@{\qquad}c@{\qquad}r@{\qquad}r}
 \text{Initial position}&\text{Final position}
      &\text{Initial page}&\text{Final page}\\ \hline
 1&8&-5&4\\
 1&8&-4&5\\
 1&12&-1&1\\
 4&7&-3&-1\\
 5&8&-1&1\\
 11&14&3&1
\end{array}
\]
Reversal exchanges the positions and their corresponding page numbers.
The turns at the other two vertices are the images of these under
$\rho$ and $\rho^2$.
\end{lemma}

\begin{proof}
For the three pairs of positions with the same Farey projection, the
intervening subpath of the link loop projects to a closed walk of
absolute signed area three, by \cref{examplelinkloop}. A closed
nonbacktracking three-edge walk bounds one Farey triangle and therefore
cannot lift to join either position in such a pair to the other.

For the remaining pairs, let $U$ be the common Farey neighbor of $A$
and $E$ other than $B$, and let $U'$ be its reflection across $OX$.
The seven Farey triangles
\[
 OXA,\quad OAY,\quad AYU,\quad AUE,\quad AEB,\quad BEC,\quad CED
\]
and their reflections across $OX$ form the polygon in
\cref{fig:exterior-turn-patch}. Enlarge it by adding the triangle
across each boundary edge, then repeating this once.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\small,line join=round]
  \foreach \v/\ang/\lab in {O/90/O,Yp/112.5/Y',Up/135/U',Ep/157.5/E',
    Dp/180/D',Cp/202.5/C',Bp/225/B',Ap/247.5/A',X/270/X,
    A/292.5/A,B/315/B,C/337.5/C,D/360/D,E/382.5/E,U/405/U,Y/427.5/Y} {
    \coordinate (\v) at (\ang:20mm);
    \node at (\ang:23.5mm) {$\lab$};
  }
  \fill[green!15] (A)--(B)--(C)--(D)--(E)--cycle;
  \fill[red!11] (Ap)--(Bp)--(Cp)--(Dp)--(Ep)--cycle;
  \draw[gray!80] (O)--(X) (O)--(Ap) (O)--(A)
    (Yp)--(Ap)--(Up) (Ap)--(Ep)--(Bp) (Ep)--(Cp)
    (Y)--(A)--(U) (A)--(E)--(B) (E)--(C);
  \draw[semithick] (O)--(Yp)--(Up)--(Ep)--(Dp)--(Cp)--(Bp)--(Ap)--(X)
    --(A)--(B)--(C)--(D)--(E)--(U)--(Y)--cycle;
\end{tikzpicture}
\caption{The fourteen Farey triangles used to start the enumeration.
The colored pentagons are the two in \cref{fig:examplelinkloop}.}
\label{fig:exterior-turn-patch}
\end{figure}

Every nonbacktracking three-edge path between distinct projected
positions lies in the enlarged polygon. Indeed, outside the original
polygon, the region beyond each boundary edge contains no other
vertices of the original polygon. Since Farey edges do not cross,
a path in that region must leave and return through the endpoints
of the boundary edge. These endpoints are distinct because the
path is simple. The part outside, together with the boundary edge,
bounds one or two Farey triangles, all in the enlargement.

For each pair $i<j$ with distinct projections, list the nonbacktracking
three-edge paths in the enlarged polygon by choosing the first
intermediate vertex and then a common neighbor of it and the final
vertex. By \cref{L:equalityinQ}, keep precisely those paths for which
following the projected link loop from $i$ to $j$ and returning along
the candidate path gives signed area zero. Discard a path if its first
or last edge lifts to an edge of the link loop. This suffices: by
$\pi$-convexity an ambient link edge joining two vertices of the loop
lies on the loop. The six paths left give the table. At either endpoint,
read the page number by counting signed steps from the preceding
Farey neighbor to the neighbor used by the path, in the direction
specified by the half twist.

For example, the turn from $11$ to $14$ projects to $B,J,C,E$, where
$J$ is the third vertex of the triangle across $BC$ from $BCE$.
The Farey neighbors $A,E,C,J$ of $B$ occur consecutively in the
positive direction, so the initial page is $3$. The other vertices
of the triangulation are related by $\rho$.
\end{proof}


\subsection{Proof of \texorpdfstring{\Cref{T:main}}{the main theorem}}

For a position at the $ab$-vertex, take the germ at the other end of
its edge and use the unique power of $\rho$ that sends that vertex
back to the $ab$-vertex. Write $\epsilon$ for the resulting involution
on positions. Comparing edge names in \eqref{E:exampleedges} and its
translates gives
\[
 \epsilon=(1\,14)(2\,5)(3\,10)(4\,11)(6\,13)(7\,8)(9\,12).
\]
For instance, the other end of $a_3$ is the translate of position $14$,
and the other end of $b_2$ is the translate of position $5$.

\begin{lemma}\label{L:example-W-forest}
The graph $W$ of the genus-three triangulation is a forest.
\end{lemma}
\begin{proof}
At the $ab$-vertex, the only classes with more than one position are
$\{1,10\}$, $\{2,9\}$ and $\{3,8\}$, by \cref{examplelinkloop}.
The classes at the other vertices are their translates under $\rho$
and $\rho^2$. A vertex of $W$ from a singleton class has degree one
and cannot lie on a circuit. Of the transpositions of $\epsilon$,
only $(3\,10)$ pairs positions from classes with more than one
position, and these classes are distinct. Thus every vertex of $W$
from such a class is incident to at most one edge joining two such
vertices. So $W$ has no circuit.
\end{proof}

\begin{lemma}\label{L:example-R-acyclic}
The graph $\cR$ of the genus-three triangulation has no directed cycle.
\end{lemma}
\begin{proof}
Use the list of exterior turns in \cref{L:example-exterior-turns}.
First ignore the page numbers. When a turn ends at position $i$, the
next turn must start at position $\epsilon(i)$ after bringing its
vertex back to the $ab$-vertex. There are no turns at positions $2$
and $9$, so a cycle cannot use a turn at their partners $5$ or $12$.
The remaining turns join $4$ to $7$, $8$ to $1$, and $14$ to $11$,
with either orientation. Since $\epsilon$ pairs $7$ with $8$, $1$ with
$14$, and $11$ with $4$, any directed cycle must cross the edge between
positions $11$ and $4$.

The turn at position $11$ uses page $3$ there, and the label at that
position is $2$. Thus \eqref{E:pagechange} gives page $1$ at position
$4$, whereas its turn uses page $-3$. The pages disagree, so there is
no transition across this edge in either direction.
\end{proof}

\begin{proof}[Proof of \Cref{T:main}]
The genus-three triangulation of \cref{SS:triangledata} is permissible
and has nonzero labels and $\pi$-convex link loops. By
\cref{L:example-W-forest,L:example-R-acyclic}, its graph $W$ is a forest
and its graph $\cR$ has no directed cycle. Hence \cref{T:concrete} gives
faithful, convex cocompact holonomy. Its image is the required surface
subgroup of $\MCG_{0,5}$.
\end{proof}

\subsection{Explicit generators}\label{SS:explicitgenerators}

Let $a,b,c$ be the standard Artin generators, realized by the half
twists on the three sides of the initial developed triangle $P_3$.
Write $\sigma$ for the order-three automorphism cycling
$a\mapsto b\mapsto c\mapsto a$. To compute holonomy, we use the
formula in \cref{R:holonomyformula}. On crossing a side of type $s$ with
signed integer $k$, the current holonomy word is multiplied on the
right by $s^k$: if the current triangle is $gP_3$, its side twist is
$gsg^{-1}$. The symmetry $\rho$ fixes the base triangle and preserves the
signed integers, so it acts on these words by $\sigma$.

The two loops in \cref{fig:genloops} give the words
\[
\begin{aligned}
 U&=c^{-3}a^2b^2c^2bc^3,\\
 V&=c^{-3}b^{-1}c^{-2}a^4b^{-2}a^3b^{-3}a^{-1}b^{-2}a^{-2}c^{-2}b^3.
\end{aligned}
\]
The holonomy subgroup is generated by $U,V$ and their images under
$\sigma$ and $\sigma^2$.

\begin{figure}[tb]
 \centering
 \resizebox{.74\linewidth}{!}{\begin{tikzpicture}[x=.82cm,y=.82cm,line join=round,line cap=round]
\definecolor{cccA}{HTML}{173B57}
\definecolor{cccB}{HTML}{9A411F}
\definecolor{cccC}{HTML}{14756F}
\definecolor{cccGreen}{HTML}{E6F2DD}
\definecolor{cccBlue}{HTML}{E7F0F8}
\definecolor{cccSand}{HTML}{F7EAE2}
\fill[cccGreen] (0.0000,0.0000)--(4.0000,0.0000)--(2.0000,-3.4600)--cycle;
\fill[cccSand] (0.0000,0.0000)--(4.0000,0.0000)--(2.0000,1.1600)--cycle;
\fill[cccSand] (0.0000,0.0000)--(2.0000,-3.4600)--(0.0000,-2.3200)--cycle;
\fill[cccSand] (4.0000,0.0000)--(2.0000,-3.4600)--(4.0000,-2.3200)--cycle;
\fill[cccBlue] (0.0000,0.0000)--(2.0000,1.1600)--(0.5600,1.7800)--cycle;
\fill[cccBlue] (4.0000,0.0000)--(2.0000,1.1600)--(3.5500,1.7800)--cycle;
\fill[cccBlue] (0.0000,0.0000)--(0.0000,-2.3200)--(-1.3200,-1.1300)--cycle;
\fill[cccBlue] (2.0000,-3.4600)--(0.0000,-2.3200)--(0.4600,-3.9300)--cycle;
\fill[cccBlue] (4.0000,0.0000)--(4.0000,-2.3200)--(5.3000,-1.1600)--cycle;
\fill[cccBlue] (2.0000,-3.4600)--(4.0000,-2.3200)--(3.5800,-3.9300)--cycle;
\fill[cccSand] (4.0000,0.0000)--(3.5500,1.7800)--(5.0500,0.9500)--cycle;
\fill[cccSand] (0.0000,0.0000)--(-1.3200,-1.1300)--(-1.3200,0.5000)--cycle;
\fill[cccGreen] (0.0000,-2.3200)--(-1.3200,-1.1300)--(-1.5800,-2.6600)--cycle;
\fill[cccSand] (2.0000,-3.4600)--(3.5800,-3.9300)--(2.1800,-4.8000)--cycle;
\draw[black!27,line width=.45pt] (0.0000,0.0000)--(4.0000,0.0000);
\draw[black!27,line width=.45pt] (4.0000,0.0000)--(2.0000,-3.4600);
\draw[black!27,line width=.45pt] (0.0000,0.0000)--(2.0000,-3.4600);
\draw[black!27,line width=.45pt] (4.0000,0.0000)--(2.0000,1.1600);
\draw[black!27,line width=.45pt] (0.0000,0.0000)--(2.0000,1.1600);
\draw[black!27,line width=.45pt] (2.0000,-3.4600)--(0.0000,-2.3200);
\draw[black!27,line width=.45pt] (0.0000,0.0000)--(0.0000,-2.3200);
\draw[black!27,line width=.45pt] (2.0000,-3.4600)--(4.0000,-2.3200);
\draw[black!27,line width=.45pt] (4.0000,0.0000)--(4.0000,-2.3200);
\draw[black!48,line width=.61pt] (2.0000,1.1600)--(0.5600,1.7800);
\draw[black!48,line width=.61pt] (0.0000,0.0000)--(0.5600,1.7800);
\draw[black!48,line width=.61pt] (2.0000,1.1600)--(3.5500,1.7800);
\draw[black!27,line width=.45pt] (4.0000,0.0000)--(3.5500,1.7800);
\draw[black!27,line width=.45pt] (0.0000,-2.3200)--(-1.3200,-1.1300);
\draw[black!27,line width=.45pt] (0.0000,0.0000)--(-1.3200,-1.1300);
\draw[black!48,line width=.61pt] (0.0000,-2.3200)--(0.4600,-3.9300);
\draw[black!48,line width=.61pt] (2.0000,-3.4600)--(0.4600,-3.9300);
\draw[black!48,line width=.61pt] (4.0000,-2.3200)--(5.3000,-1.1600);
\draw[black!48,line width=.61pt] (4.0000,0.0000)--(5.3000,-1.1600);
\draw[black!48,line width=.61pt] (4.0000,-2.3200)--(3.5800,-3.9300);
\draw[black!27,line width=.45pt] (2.0000,-3.4600)--(3.5800,-3.9300);
\draw[black!48,line width=.61pt] (3.5500,1.7800)--(5.0500,0.9500);
\draw[black!48,line width=.61pt] (4.0000,0.0000)--(5.0500,0.9500);
\draw[black!48,line width=.61pt] (-1.3200,-1.1300)--(-1.3200,0.5000);
\draw[black!48,line width=.61pt] (0.0000,0.0000)--(-1.3200,0.5000);
\draw[black!48,line width=.61pt] (-1.3200,-1.1300)--(-1.5800,-2.6600);
\draw[black!48,line width=.61pt] (0.0000,-2.3200)--(-1.5800,-2.6600);
\draw[black!48,line width=.61pt] (3.5800,-3.9300)--(2.1800,-4.8000);
\draw[black!48,line width=.61pt] (2.0000,-3.4600)--(2.1800,-4.8000);
\tikzset{loop stroke/.style={line width=.89pt,postaction={decorate},
  decoration={markings,mark=at position .53 with
    {\arrow{Stealth[length=1.5mm,width=1.1mm]}}}}}
\coordinate (loopBase) at (2,-1.1533);
\coordinate (arcCenter) at (2,-3.46);
\coordinate (blueTwoUpper) at (4.32335,1.35208);
\coordinate (blueThreeRight) at (4.55002,-1.82921);
\coordinate (blueTwoLower) at ($(arcCenter)+(-163.028083:.78)$);
\coordinate (blueThreeLower) at ($(arcCenter)+(-82.349349:.78)$);
\draw[loop stroke,red!76!black] (loopBase)
  .. controls (1.76,-.27887) and (1.25063,.61428) .. (1.28,1.47);
\draw[loop stroke,red!76!black] (4.525,.475)
  .. controls (3.75972,.51067) and (2.84167,-.61053) .. (loopBase);
\draw[loop stroke,blue!68!black] (loopBase)
  .. controls (2.77445,-.31817) and (3.64926,.44431) .. (blueTwoUpper);
\draw[loop stroke,blue!68!black] (blueThreeRight)
  .. controls (3.81906,-1.41004) and (2.85001,-1.37860) .. (loopBase);
\draw[blue!68!black,line width=.89pt,postaction={decorate},decoration={markings,
  mark=at position .24 with {\arrow{Stealth[length=1.5mm,width=1.1mm]}},
  mark=at position .69 with {\arrow{Stealth[length=1.5mm,width=1.1mm]}}}]
  (blueTwoLower) arc[start angle=-163.028083,end angle=-442.349349,radius=.78];
\node[circle,fill=white,draw=red!76!black,text=red!76!black,inner sep=.55pt,font=\tiny\bfseries] at (1.2800,1.4700) {1};
\node[circle,fill=white,draw=red!76!black,text=red!76!black,inner sep=.55pt,font=\tiny\bfseries] at (4.5250,0.4750) {1};
\node[circle,fill=white,draw=blue!68!black,text=blue!68!black,inner sep=.55pt,font=\tiny\bfseries] at (blueTwoUpper) {2};
\node[circle,fill=white,draw=blue!68!black,text=blue!68!black,inner sep=.55pt,font=\tiny\bfseries] at (blueTwoLower) {2};
\node[circle,fill=white,draw=blue!68!black,text=blue!68!black,inner sep=.55pt,font=\tiny\bfseries] at (blueThreeLower) {3};
\node[circle,fill=white,draw=blue!68!black,text=blue!68!black,inner sep=.55pt,font=\tiny\bfseries] at (blueThreeRight) {3};
\fill[black] (2.0000,-1.1533) circle[radius=1.55pt];
\node[font=\scriptsize,anchor=north,inner sep=1pt] at (2.0000,-1.2700) {$P_3$};
\end{tikzpicture}}
 \caption{The loops for $U$ (red) and $V$ (blue), based at the dot in
 $P_3$. At a numbered circle continue at the other circle of the same
 number: $1$ crosses $b_1$, $2$ crosses $a_2$, and $3$ crosses $a_5$.
 See \cref{fig:pairedexample} for the signed edge labels.}
 \label{fig:genloops}
\end{figure}

The fact that these six elements generate the fundamental group of the genus-three surface is a standard topological argument.

\begin{remark} 
The symmetry $\rho$ also allows us to give a four-generator convex cocompact orbifold subgroup of $\MCG_{0,5}^{\{N,S\}}$, which is virtually the genus-three example given above. 
The symmetry $\rho$ permutes the
edges and vertices freely and fixes exactly the centers of $P_3$ and
$N_0$. 
Its orbifold quotient is a torus with two cone points of order $3$. The standard orbifold presentation uses four
generators: two torus generators and one loop around each cone point. These generators are elements of $\MCG_{0,5}^{\{N,S\}}$, but not all are in the Artin subgroup $A(\tilde{A}_2)$.
\end{remark}

\bibliographystyle{amsalpha}

\bibliography{bibliography}

@misc{Boyd,
      title={An introduction to the geometric and combinatorial group theory of Artin groups
}, 
      author={Rachael Boyd
},
      year={2026},
      note={arXiv:2601.08658},
}

@article {HaettelLattices,
    AUTHOR = {Haettel, Thomas},
     TITLE = {Lattices, injective metrics and the {$K(\pi,1)$} conjecture},
   JOURNAL = {Algebr. Geom. Topol.},
  FJOURNAL = {Algebraic \& Geometric Topology},
    VOLUME = {24},
      YEAR = {2024},
    NUMBER = {7},
     PAGES = {4007--4060},
}

@article {Squier,
    AUTHOR = {Squier, Craig C.},
     TITLE = {On certain {$3$}-generator {A}rtin groups},
   JOURNAL = {Trans. Amer. Math. Soc.},
  FJOURNAL = {Transactions of the American Mathematical Society},
    VOLUME = {302},
      YEAR = {1987},
    NUMBER = {1},
     PAGES = {117--124},
}

@article {HuangJankiewiczPrzytycki,
    AUTHOR = {Huang, Jingyin and Jankiewicz, Kasia and Przytycki, Piotr},
     TITLE = {Cocompactly cubulated 2-dimensional {A}rtin groups},
   JOURNAL = {Comment. Math. Helv.},
  FJOURNAL = {Commentarii Mathematici Helvetici. A Journal of the Swiss
              Mathematical Society},
    VOLUME = {91},
      YEAR = {2016},
    NUMBER = {3},
     PAGES = {519--542},
}

@misc{AranaHerreraWright,
      title={The geometry of totally geodesic subvarieties of moduli spaces of Riemann surfaces
}, 
      author={Francisco Arana-Herrera and Alex Wright
},
      year={2025},
      note={arXiv:2412.16330},
}

@article {RafiSchleimer,
    AUTHOR = {Rafi, Kasra and Schleimer, Saul},
     TITLE = {Covers and the curve complex},
   JOURNAL = {Geom. Topol.},
  FJOURNAL = {Geometry \& Topology},
    VOLUME = {13},
      YEAR = {2009},
    NUMBER = {4},
     PAGES = {2141--2162},
}

@article {BirmanHilden,
    AUTHOR = {Birman, Joan S. and Hilden, Hugh M.},
     TITLE = {On isotopies of homeomorphisms of {R}iemann surfaces},
   JOURNAL = {Ann. of Math. (2)},
  FJOURNAL = {Annals of Mathematics. Second Series},
    VOLUME = {97},
      YEAR = {1973},
     PAGES = {424--439},
}

@article {GekhtmanMarkovic,
    AUTHOR = {Gekhtman, Dmitri and Markovic, Vladimir},
     TITLE = {Classifying complex geodesics for the {C}arath\'{e}odory
              metric on low-dimensional {T}eichm\"{u}ller spaces},
   JOURNAL = {J. Anal. Math.},
  FJOURNAL = {Journal d'Analyse Math\'{e}matique},
    VOLUME = {140},
      YEAR = {2020},
    NUMBER = {2},
     PAGES = {669--694},
}

@article {McCammond,
    AUTHOR = {McCammond, Jon},
     TITLE = {The mysterious geometry of {A}rtin groups},
   JOURNAL = {Winter Braids Lect. Notes},
  FJOURNAL = {Winter Braids Lecture Notes},
    VOLUME = {4},
      YEAR = {2017},
    NUMBER = {Winter Braids VII (Caen, 2017)},
     PAGES = {Exp. No. 1, 30},
}

@article {BradyMcCammondLarge,
    AUTHOR = {Brady, Thomas and McCammond, Jonathan P.},
     TITLE = {Three-generator {A}rtin groups of large type are biautomatic},
   JOURNAL = {J. Pure Appl. Algebra},
  FJOURNAL = {Journal of Pure and Applied Algebra},
    VOLUME = {151},
      YEAR = {2000},
    NUMBER = {1},
     PAGES = {1--9},
}

@misc{HuangOsajdaQuasi,
      title={Quasi-Euclidean tilings over 2-dimensional Artin groups and their applications
}, 
      author={Jingyin Huang and Damian Osajda
},
      year={2020},
      note={To appear in Memoirs of the American Mathematical Society; arXiv:1711.00122},
}

@article {CalvezCisneros,
    AUTHOR = {Calvez, Matthieu and Cisneros de la Cruz, Bruno A.},
     TITLE = {Curve graphs for {A}rtin-{T}its groups of type {$B$}, {$\widetilde A$}
              and {$\widetilde C$} are hyperbolic},
   JOURNAL = {Trans. London Math. Soc.},
  FJOURNAL = {Transactions of the London Mathematical Society},
    VOLUME = {8},
      YEAR = {2021},
    NUMBER = {1},
     PAGES = {151--173},
}

@article {VaskouAutomorphisms,
    AUTHOR = {Vaskou, Nicolas},
     TITLE = {Automorphisms of large-type free-of-infinity {A}rtin groups},
   JOURNAL = {Geom. Dedicata},
  FJOURNAL = {Geometriae Dedicata},
    VOLUME = {219},
      YEAR = {2025},
    NUMBER = {1},
     PAGES = {Paper No. 16, 20},
}

@article {VaskouAcylindrical,
    AUTHOR = {Vaskou, Nicolas},
     TITLE = {Acylindrical hyperbolicity for {A}rtin groups of dimension 2},
   JOURNAL = {Geom. Dedicata},
  FJOURNAL = {Geometriae Dedicata},
    VOLUME = {216},
      YEAR = {2022},
    NUMBER = {1},
     PAGES = {Paper No. 7, 28},
}

@misc{JonesVaskou,
      title={Fixed subgroups in Artin groups
}, 
      author={Oli Jones and Nicolas Vaskou
},
      year={2024},
      note={arXiv:2407.11839},
}

@misc{HuangOsajdaVaskou,
      title={Rigidity and classification results for large-type Artin groups
}, 
      author={Jingyin Huang and Damian Osajda and Nicolas Vaskou
},
      year={2024},
      note={arXiv:2407.19940},
}

@article {CumplidoMartinVaskou,
    AUTHOR = {Cumplido, Mar\'{\i}a and Martin, Alexandre and Vaskou,
              Nicolas},
     TITLE = {Parabolic subgroups of large-type {A}rtin groups},
   JOURNAL = {Math. Proc. Cambridge Philos. Soc.},
  FJOURNAL = {Mathematical Proceedings of the Cambridge Philosophical
              Society},
    VOLUME = {174},
      YEAR = {2023},
    NUMBER = {2},
     PAGES = {393--414},
}

@book {K3,
     TITLE = {K3---a new problem list in low-dimensional topology},
    SERIES = {Mathematical Surveys and Monographs},
    VOLUME = {295},
    EDITOR = {\.{I}nan\c{c} Baykur, R. and Kirby, Robion C. and Ruberman,
              Daniel},
 PUBLISHER = {American Mathematical Society, Providence, RI},
      YEAR = {[2026] \copyright 2026},
     PAGES = {xi+430},
}

@misc{GekhtmanMa,
      title={Dynamics of subgroups of mapping class groups
}, 
      author={Ilya Gekhtman and Biao Ma
},
      year={2023},
      note={arXiv:2311.03779},
}

@misc{DDLRS,
      title={Hierarchically Hyperbolic Surface-by-surface Groups}, 
      author={Spencer Dowdall and Matthew Gentry Durham and Chris Leininger and Jacob Russell and Alessandro Sisto
},
      year={2026},
      note={arXiv:2609.40240},
}

@article {TaylorTiozzo,
    AUTHOR = {Taylor, Samuel J. and Tiozzo, Giulio},
     TITLE = {Random extensions of free groups and surface groups are
              hyperbolic},
   JOURNAL = {Int. Math. Res. Not. IMRN},
  FJOURNAL = {International Mathematics Research Notices. IMRN},
      YEAR = {2016},
    NUMBER = {1},
     PAGES = {294--310},
}

@misc{Kapovich,
      title={On normal subgroups in the fundamental groups of complex surfaces
}, 
      author={Michael Kapovich
},
      year={1998},
      note={arXiv:9808085},
}

@article {KapovichLeeb,
    AUTHOR = {Kapovich, Michael and Leeb, Bernhard},
     TITLE = {Actions of discrete groups on nonpositively curved spaces},
   JOURNAL = {Math. Ann.},
  FJOURNAL = {Mathematische Annalen},
    VOLUME = {306},
      YEAR = {1996},
    NUMBER = {2},
     PAGES = {341--352},
}

@article {KahnWright,
    AUTHOR = {Kahn, Jeremy and Wright, Alex},
     TITLE = {Nearly {F}uchsian surface subgroups of finite covolume
              {K}leinian groups},
   JOURNAL = {Duke Math. J.},
  FJOURNAL = {Duke Mathematical Journal},
    VOLUME = {170},
      YEAR = {2021},
    NUMBER = {3},
     PAGES = {503--573},
}

@inproceedings {HamenstadtActions,
    AUTHOR = {Hamenst\"{a}dt, Ursula},
     TITLE = {Actions of the mappings class group},
 BOOKTITLE = {Proceedings of the {I}nternational {C}ongress of
              {M}athematicians. {V}olume {II}},
     PAGES = {1002--1021},
 PUBLISHER = {Hindustan Book Agency, New Delhi},
      YEAR = {2010},
}

@article {WrightSpheres,
    AUTHOR = {Wright, Alex},
     TITLE = {Spheres in the curve graph and linear connectivity of the
              {G}romov boundary},
   JOURNAL = {Commun. Am. Math. Soc.},
  FJOURNAL = {Communications of the American Mathematical Society},
    VOLUME = {4},
      YEAR = {2024},
     PAGES = {548--577},
}

@article {ChaikaHensel,
    AUTHOR = {Chaika, Jon and Hensel, Sebastian},
     TITLE = {Path-connectivity of the set of uniquely ergodic and cobounded
              foliations},
   JOURNAL = {Geom. Dedicata},
  FJOURNAL = {Geometriae Dedicata},
    VOLUME = {218},
      YEAR = {2024},
    NUMBER = {6},
     PAGES = {Paper No. 109, 43},
}

@article {RussellSprianoTran,
    AUTHOR = {Russell, Jacob and Spriano, Davide and Tran, Hung Cong},
     TITLE = {The local-to-global property for {M}orse quasi-geodesics},
   JOURNAL = {Math. Z.},
  FJOURNAL = {Mathematische Zeitschrift},
    VOLUME = {300},
      YEAR = {2022},
    NUMBER = {2},
     PAGES = {1557--1602},
}

@misc{ABDHMW,
      title={Constructing reducibly geometrically finite subgroups of the mapping class group
}, 
      author={Tarik Aougab and Harrison Bray and Spencer Dowdall and Hannah Hoganson and Sara Maloni and Brandis Whitfield
},
      year={2026},
      note={arXiv:2501.13234},
}

@incollection {MosherSurvey,
    AUTHOR = {Mosher, Lee},
     TITLE = {Geometric survey of subgroups of mapping class groups},
 BOOKTITLE = {Handbook of {T}eichm\"{u}ller theory. {V}ol. {I}},
    SERIES = {IRMA Lect. Math. Theor. Phys.},
    VOLUME = {11},
     PAGES = {387--410},
 PUBLISHER = {Eur. Math. Soc., Z\"{u}rich},
      YEAR = {2007},
}

@incollection {HamenstadtProblems,
    AUTHOR = {Hamenst\"{a}dt, Ursula},
     TITLE = {Geometric properties of the mapping class group},
 BOOKTITLE = {Problems on mapping class groups and related topics},
    SERIES = {Proc. Sympos. Pure Math.},
    VOLUME = {74},
     PAGES = {215--232},
 PUBLISHER = {Amer. Math. Soc., Providence, RI},
      YEAR = {2006},
      ISBN = {978-0-8218-3838-9; 0-8218-3838-5},
   MRCLASS = {32G15 (20F65 30F60 57M50 57M60)},
  MRNUMBER = {2264542},
MRREVIEWER = {Athanase\ Papadopoulos},
       DOI = {10.1090/pspum/074/2264542},
       URL = {https://doi-org.proxy.lib.umich.edu/10.1090/pspum/074/2264542},
}

@article {CrispSageevSapir,
    AUTHOR = {Crisp, John and Sageev, Michah and Sapir, Mark},
     TITLE = {Surface subgroups of right-angled {A}rtin groups},
   JOURNAL = {Internat. J. Algebra Comput.},
  FJOURNAL = {International Journal of Algebra and Computation},
    VOLUME = {18},
      YEAR = {2008},
    NUMBER = {3},
     PAGES = {443--491},
}

@article {CordesDurham,
    AUTHOR = {Cordes, Matthew and Durham, Matthew Gentry},
     TITLE = {Boundary convex cocompactness and stability of subgroups of
              finitely generated groups},
   JOURNAL = {Int. Math. Res. Not. IMRN},
  FJOURNAL = {International Mathematics Research Notices. IMRN},
      YEAR = {2019},
    NUMBER = {6},
     PAGES = {1699--1724},

}

@article {KimStable,
    AUTHOR = {Kim, Heejoung},
     TITLE = {Stable subgroups and {M}orse subgroups in mapping class
              groups},
   JOURNAL = {Internat. J. Algebra Comput.},
  FJOURNAL = {International Journal of Algebra and Computation},
    VOLUME = {29},
      YEAR = {2019},
    NUMBER = {5},
     PAGES = {893--903},
}

@misc{ChoiKim,
      title={Invariant measures on the space of measured laminations for subgroups of mapping class group
}, 
      author={Inhyeok Choi and Dongryul M. Kim},
      year={2025},
      note={arXiv:2510.23256},
}

@misc{Ryang,
      title={Pseudo-Anosov subgroups of surface bundles over tori
}, 
      author={Junmo Ryang
},
      year={2025},
      note={arXiv:2505.07848},
}

@article {DahmaniFujiwara,
    AUTHOR = {Dahmani, Fran\c{c}ois and Fujiwara, Koji},
     TITLE = {Copies of one-ended groups in mapping class groups},
   JOURNAL = {Groups Geom. Dyn.},
  FJOURNAL = {Groups, Geometry, and Dynamics},
    VOLUME = {3},
      YEAR = {2009},
    NUMBER = {3},
     PAGES = {359--377},
}

@article {ChesserLeininger,
    AUTHOR = {Chesser, Marissa and Leininger, Christopher J.},
     TITLE = {Purely pseudo-{A}nosov subgroups of the genus 2 handlebody
              group},
   JOURNAL = {Groups Geom. Dyn.},
  FJOURNAL = {Groups, Geometry, and Dynamics},
    VOLUME = {20},
      YEAR = {2026},
    NUMBER = {2},
     PAGES = {475--485},
}

@misc{Hamenstaedt,
      title={Word hyperbolic extensions of surface groups
}, 
      author={Ursula Hamenstaedt},
      year={2005},
      note={arXiv:0505244},
}

@article {KentChristopherUniform,
    AUTHOR = {Kent, IV, Richard P. and Leininger, Christopher J.},
     TITLE = {Uniform convergence in the mapping class group},
   JOURNAL = {Ergodic Theory Dynam. Systems},
  FJOURNAL = {Ergodic Theory and Dynamical Systems},
    VOLUME = {28},
      YEAR = {2008},
    NUMBER = {4},
     PAGES = {1177--1195},
}

@article {DurhamTaylor,
    AUTHOR = {Durham, Matthew Gentry and Taylor, Samuel J.},
     TITLE = {Convex cocompactness and stability in mapping class groups},
   JOURNAL = {Algebr. Geom. Topol.},
  FJOURNAL = {Algebraic \& Geometric Topology},
    VOLUME = {15},
      YEAR = {2015},
    NUMBER = {5},
     PAGES = {2839--2859},
}

@article {MangahasTaylor,
    AUTHOR = {Mangahas, Johanna and Taylor, Samuel J.},
     TITLE = {Convex cocompactness in mapping class groups via
              quasiconvexity in right-angled {A}rtin groups},
   JOURNAL = {Proc. Lond. Math. Soc. (3)},
  FJOURNAL = {Proceedings of the London Mathematical Society. Third Series},
    VOLUME = {112},
      YEAR = {2016},
    NUMBER = {5},
     PAGES = {855--881},
}

@article {Tshishiku,
    AUTHOR = {Tshishiku, Bena},
     TITLE = {Convex-compact subgroups of the {G}oeritz group},
   JOURNAL = {Trans. Amer. Math. Soc.},
  FJOURNAL = {Transactions of the American Mathematical Society},
    VOLUME = {377},
      YEAR = {2024},
    NUMBER = {1},
     PAGES = {271--322},
}

@article {Bowditch,
    AUTHOR = {Bowditch, Brian H.},
     TITLE = {Atoroidal surface bundles over surfaces},
   JOURNAL = {Geom. Funct. Anal.},
  FJOURNAL = {Geometric and Functional Analysis},
    VOLUME = {19},
      YEAR = {2009},
    NUMBER = {4},
     PAGES = {943--988},
}

@article {FarbMosher,
    AUTHOR = {Farb, Benson and Mosher, Lee},
     TITLE = {Convex cocompact subgroups of mapping class groups},
   JOURNAL = {Geom. Topol.},
  FJOURNAL = {Geometry and Topology},
    VOLUME = {6},
      YEAR = {2002},
     PAGES = {91--152},
}

@incollection {Mosher,
    AUTHOR = {Mosher, Lee},
     TITLE = {Problems in the geometry of surface group extensions},
 BOOKTITLE = {Problems on mapping class groups and related topics},
    SERIES = {Proc. Sympos. Pure Math.},
    VOLUME = {74},
     PAGES = {245--256},
 PUBLISHER = {Amer. Math. Soc., Providence, RI},
      YEAR = {2006},
}

@article {KentLeiningerShadows,
    AUTHOR = {Kent, IV, Richard P. and Leininger, Christopher J.},
     TITLE = {Shadows of mapping class groups: capturing convex
              cocompactness},
   JOURNAL = {Geom. Funct. Anal.},
  FJOURNAL = {Geometric and Functional Analysis},
    VOLUME = {18},
      YEAR = {2008},
    NUMBER = {4},
     PAGES = {1270--1325},
}

@article {LeiningerSchleimer,
    AUTHOR = {Leininger, Christopher J. and Schleimer, Saul},
     TITLE = {Hyperbolic spaces in {T}eichm\"{u}ller spaces},
   JOURNAL = {J. Eur. Math. Soc. (JEMS)},
  FJOURNAL = {Journal of the European Mathematical Society (JEMS)},
    VOLUME = {16},
      YEAR = {2014},
    NUMBER = {12},
     PAGES = {2669--2692},
}

@article {JankiewiczSchreve,
    AUTHOR = {Jankiewicz, Kasia and Schreve, Kevin},
     TITLE = {Right-angled {A}rtin subgroups of {A}rtin groups},
   JOURNAL = {J. Lond. Math. Soc. (2)},
  FJOURNAL = {Journal of the London Mathematical Society. Second Series},
    VOLUME = {106},
      YEAR = {2022},
    NUMBER = {2},
     PAGES = {818--854},
}

@article {KentLeiningerSchleimer,
    AUTHOR = {Kent, IV, Richard P. and Leininger, Christopher J. and
              Schleimer, Saul},
     TITLE = {Trees and mapping class groups},
   JOURNAL = {J. Reine Angew. Math.},
  FJOURNAL = {Journal f\"{u}r die Reine und Angewandte Mathematik. [Crelle's
              Journal]},
    VOLUME = {637},
      YEAR = {2009},
     PAGES = {1--21},
}

@article {KoberdaMangahasTaylor,
    AUTHOR = {Koberda, Thomas and Mangahas, Johanna and Taylor, Samuel J.},
     TITLE = {The geometry of purely loxodromic subgroups of right-angled
              {A}rtin groups},
   JOURNAL = {Trans. Amer. Math. Soc.},
  FJOURNAL = {Transactions of the American Mathematical Society},
    VOLUME = {369},
      YEAR = {2017},
    NUMBER = {11},
     PAGES = {8179--8208},
      ISSN = {0002-9947,1088-6850},
   MRCLASS = {20F36 (57M07)},
  MRNUMBER = {3695858},
MRREVIEWER = {Ioannis\ Diamantis},
       DOI = {10.1090/tran/6933},
       URL = {https://doi.org/10.1090/tran/6933},
}

@article {Vokes,
    AUTHOR = {Vokes, Kate M.},
     TITLE = {Hierarchical hyperbolicity of graphs of multicurves},
   JOURNAL = {Algebr. Geom. Topol.},
  FJOURNAL = {Algebraic \& Geometric Topology},
    VOLUME = {22},
      YEAR = {2022},
    NUMBER = {1},
     PAGES = {113--151},
}

@article {MjSardar,
    AUTHOR = {Mj, Mahan and Sardar, Pranab},
     TITLE = {A combination theorem for metric bundles},
   JOURNAL = {Geom. Funct. Anal.},
  FJOURNAL = {Geometric and Functional Analysis},
    VOLUME = {22},
      YEAR = {2012},
    NUMBER = {6},
     PAGES = {1636--1707},
}

@misc{KentLeininger,
      title={Atoroidal surface bundles
}, 
      author={Autumn E. Kent and Christopher J. Leininger},
      year={2024},
      note={arXiv:2405.12067},
}

@misc{Haettel,
      title={A link condition for simplicial complexes, and CUB spaces}, 
      author={Thomas Haettel
},
      year={2026},
      note={arXiv:2211.07857},
}

@article {HagenSisto,
    AUTHOR = {Hagen, Mark and Sisto, Alessandro},
     TITLE = {Some examples of separable convex-cocompact subgroups},
   JOURNAL = {Bull. Lond. Math. Soc.},
  FJOURNAL = {Bulletin of the London Mathematical Society},
    VOLUME = {55},
      YEAR = {2023},
    NUMBER = {5},
     PAGES = {2242--2257},
}

@article {AbbottHull,
    AUTHOR = {Abbott, Carolyn and Hull, Michael},
     TITLE = {Random walks and quasi-convexity in acylindrically hyperbolic
              groups},
   JOURNAL = {J. Topol.},
  FJOURNAL = {Journal of Topology},
    VOLUME = {14},
      YEAR = {2021},
    NUMBER = {3},
     PAGES = {992--1026},
}

@article {MartinPrzytycki,
    AUTHOR = {Martin, Alexandre and Przytycki, Piotr},
     TITLE = {Acylindrical actions for two-dimensional {A}rtin groups of
              hyperbolic type},
   JOURNAL = {Int. Math. Res. Not. IMRN},
  FJOURNAL = {International Mathematics Research Notices. IMRN},
      YEAR = {2022},
    NUMBER = {17},
     PAGES = {13099--13127},
}

@misc{Kopreski,
      title={Multiarc and curve graphs are hierarchically hyperbolic}, 
      author={Michael C. Kopreski},
      year={2023},
      note={arXiv:2311.04356},
}

@article {KopreskiPrescribed,
    AUTHOR = {Kopreski, Michael C.},
     TITLE = {Prescribed arc graphs},
   JOURNAL = {Geom. Dedicata},
  FJOURNAL = {Geometriae Dedicata},
    VOLUME = {219},
      YEAR = {2025},
    NUMBER = {4},
     PAGES = {Paper No. 60, 19},
}

@article {MasurSchleimer,
    AUTHOR = {Masur, Howard and Schleimer, Saul},
     TITLE = {The geometry of the disk complex},
   JOURNAL = {J. Amer. Math. Soc.},
  FJOURNAL = {Journal of the American Mathematical Society},
    VOLUME = {26},
      YEAR = {2013},
    NUMBER = {1},
     PAGES = {1--62},
}

@misc{Vaskou,
      title={The isomorphism problem for large-type Artin groups}, 
      author={Nicolas Vaskou},
      year={2022},
      note={arXiv:2201.08329},
}

@article {HaettelHuang,
    AUTHOR = {Haettel, Thomas and Huang, Jingyin},
     TITLE = {Lattices, {G}arside structures and weakly modular graphs},
   JOURNAL = {J. Algebra},
  FJOURNAL = {Journal of Algebra},
    VOLUME = {656},
      YEAR = {2024},
     PAGES = {226--258},
}

@article {MartinPrzytyckiAbelianSubgroups,
    AUTHOR = {Martin, Alexandre and Przytycki, Piotr},
     TITLE = {Abelian subgroups of two-dimensional {A}rtin groups},
   JOURNAL = {Bull. Lond. Math. Soc.},
  FJOURNAL = {Bulletin of the London Mathematical Society},
    VOLUME = {53},
      YEAR = {2021},
    NUMBER = {5},
     PAGES = {1338--1350},
}

@article {DowdallKentLeininger,
    AUTHOR = {Dowdall, Spencer and Kent, IV, Richard P. and Leininger,
              Christopher J.},
     TITLE = {Pseudo-{A}nosov subgroups of fibered 3-manifold groups},
   JOURNAL = {Groups Geom. Dyn.},
  FJOURNAL = {Groups, Geometry, and Dynamics},
    VOLUME = {8},
      YEAR = {2014},
    NUMBER = {4},
     PAGES = {1247--1282},
}

@article {Udall,
    AUTHOR = {Udall, Brian},
     TITLE = {Combinations of parabolically geometrically finite groups and
              their geometry},
   JOURNAL = {Groups Geom. Dyn.},
  FJOURNAL = {Groups, Geometry, and Dynamics},
    VOLUME = {20},
      YEAR = {2026},
    NUMBER = {3},
     PAGES = {905--969},
}

@article {LeiningerRussell,
    AUTHOR = {Leininger, Christopher J. and Russell, Jacob},
     TITLE = {Pseudo-{A}nosov subgroups of general fibered 3-manifold
              groups},
   JOURNAL = {Trans. Amer. Math. Soc. Ser. B},
  FJOURNAL = {Transactions of the American Mathematical Society. Series B},
    VOLUME = {10},
      YEAR = {2023},
     PAGES = {1141--1172},
}

@article {FarbMosherGeometry,
    AUTHOR = {Farb, B. and Mosher, L.},
     TITLE = {The geometry of surface-by-free groups},
   JOURNAL = {Geom. Funct. Anal.},
  FJOURNAL = {Geometric and Functional Analysis},
    VOLUME = {12},
      YEAR = {2002},
    NUMBER = {5},
     PAGES = {915--963},
}

@article {Fujiwara,
    AUTHOR = {Fujiwara, Koji},
     TITLE = {Subgroups generated by two pseudo-{A}nosov elements in a
              mapping class group. {II}. {U}niform bound on exponents},
   JOURNAL = {Trans. Amer. Math. Soc.},
  FJOURNAL = {Transactions of the American Mathematical Society},
    VOLUME = {367},
      YEAR = {2015},
    NUMBER = {6},
     PAGES = {4377--4405},
}

@article {KimAlg,
    AUTHOR = {Kim, Heejoung},
     TITLE = {Algorithms detecting stability and {M}orseness for finitely
              generated groups},
   JOURNAL = {J. Algebra},
  FJOURNAL = {Journal of Algebra},
    VOLUME = {554},
      YEAR = {2020},
     PAGES = {106--138},
}

@article {AramayonaLeiningerSouto,
    AUTHOR = {Aramayona, Javier and Leininger, Christopher J. and Souto,
              Juan},
     TITLE = {Injections of mapping class groups},
   JOURNAL = {Geom. Topol.},
  FJOURNAL = {Geometry \& Topology},
    VOLUME = {13},
      YEAR = {2009},
    NUMBER = {5},
     PAGES = {2523--2541},
}

@article {AramayonaBuxFlechsigPetrosyanWu,
    AUTHOR = {Aramayona, Javier and Bux, Kai-Uwe and Flechsig, Jonas and
              Petrosyan, Nansen and Wu, Xiaolei},
     TITLE = {Asymptotic mapping class groups of {C}antor manifolds and
              their finiteness properties},
      NOTE = {With an appendix by Oscar Randal-Williams},
   JOURNAL = {Rev. Mat. Iberoam.},
  FJOURNAL = {Revista Matem\'{a}tica Iberoamericana},
    VOLUME = {40},
      YEAR = {2024},
    NUMBER = {6},
     PAGES = {2003--2072},
}

@article {CharneyCrisp,
    AUTHOR = {Charney, Ruth and Crisp, John},
     TITLE = {Automorphism groups of some affine and finite type {A}rtin
              groups},
   JOURNAL = {Math. Res. Lett.},
  FJOURNAL = {Mathematical Research Letters},
    VOLUME = {12},
      YEAR = {2005},
    NUMBER = {2-3},
     PAGES = {321--333},
}

@article {Crisp,
    AUTHOR = {Crisp, John},
     TITLE = {Automorphisms and abstract commensurators of 2-dimensional
              {A}rtin groups},
   JOURNAL = {Geom. Topol.},
  FJOURNAL = {Geometry and Topology},
    VOLUME = {9},
      YEAR = {2005},
     PAGES = {1381--1441},
}

@article {CharneyDavis,
    AUTHOR = {Charney, Ruth and Davis, Michael W.},
     TITLE = {The {$K(\pi,1)$}-problem for hyperplane complements associated
              to infinite reflection groups},
   JOURNAL = {J. Amer. Math. Soc.},
  FJOURNAL = {Journal of the American Mathematical Society},
    VOLUME = {8},
      YEAR = {1995},
    NUMBER = {3},
     PAGES = {597--627},
}

@article {BestvinaBrombergKentLeininger,
    AUTHOR = {Bestvina, Mladen and Bromberg, Kenneth and Kent, Autumn E. and
              Leininger, Christopher J.},
     TITLE = {Undistorted purely pseudo-{A}nosov groups},
   JOURNAL = {J. Reine Angew. Math.},
  FJOURNAL = {Journal f\"{u}r die Reine und Angewandte Mathematik. [Crelle's
              Journal]},
    VOLUME = {760},
      YEAR = {2020},
     PAGES = {213--227},
}

@article {Hatcher,
    AUTHOR = {Hatcher, Allen},
     TITLE = {On triangulations of surfaces},
   JOURNAL = {Topology Appl.},
  FJOURNAL = {Topology and its Applications},
    VOLUME = {40},
      YEAR = {1991},
    NUMBER = {2},
     PAGES = {189--194},
}

@article {Charney,
    AUTHOR = {Charney, Ruth},
     TITLE = {The {D}eligne complex for the four-strand braid group},
   JOURNAL = {Trans. Amer. Math. Soc.},
  FJOURNAL = {Transactions of the American Mathematical Society},
    VOLUME = {356},
      YEAR = {2004},
    NUMBER = {10},
     PAGES = {3881--3897},
}

@book {BridsonHaefliger,
    AUTHOR = {Bridson, Martin R. and Haefliger, Andr\'{e}},
     TITLE = {Metric spaces of non-positive curvature},
    SERIES = {Grundlehren der mathematischen Wissenschaften [Fundamental
              Principles of Mathematical Sciences]},
    VOLUME = {319},
 PUBLISHER = {Springer-Verlag, Berlin},
      YEAR = {1999},
     PAGES = {xxii+643},
}

@article {BridsonSS,
    AUTHOR = {Bridson, Martin R.},
     TITLE = {On the semisimplicity of polyhedral isometries},
   JOURNAL = {Proc. Amer. Math. Soc.},
  FJOURNAL = {Proceedings of the American Mathematical Society},
    VOLUME = {127},
      YEAR = {1999},
    NUMBER = {7},
     PAGES = {2143--2146},
}

@misc{SoftwareFlipper,
  author = {Bell, Mark C.},
  title = {\texttt{flipper}},
  howpublished = {\url{https://github.com/MarkCBell/flipper}}
}

@misc{SoftwareGAP,
  author = {{The GAP Group}},
  title = {{GAP}: Groups, Algorithms, and Programming},
  howpublished = {\url{https://www.gap-system.org/}}
}

@misc{SoftwareKBMAG,
  author = {Holt, Derek F.},
  title = {{KBMAG}: Knuth--Bendix in Monoids and Automatic Groups},
  howpublished = {\url{https://gap-packages.github.io/kbmag/}}
}

@inproceedings{SoftwareOpenFst,
  author = {Allauzen, Cyril and Riley, Michael and Schalkwyk, Johan and Skut, Wojciech and Mohri, Mehryar},
  title = {{OpenFst}: A General and Efficient Weighted Finite-State Transducer Library},
  booktitle = {Implementation and Application of Automata},
  publisher = {Springer},
  year = {2007},
  pages = {11--23}
}

@inproceedings{SoftwarePynini,
  author = {Gorman, Kyle},
  title = {{Pynini}: A {Python} Library for Weighted Finite-State Grammar Compilation},
  booktitle = {Proceedings of the SIGFSM Workshop on Statistical NLP and Weighted Automata},
  year = {2016},
  pages = {75--80},
  doi = {10.18653/v1/W16-2409}
}

@misc{PengHexagon2026,
  author = {Peng, Xuyang},
  title = {Convex cocompact surface subgroups and hyperbolic surface-by-surface groups},
  year = {2026},
  howpublished = {Hexagon, 2612.02643v1},
  note = {\url{https://hexagonmath.org/2612.02643v1}; contributed by Xuyang Peng, with proofs and manuscript generated by GPT-6.3 Astra}
}

\end{document}